\documentclass[11pt,letterpaper]{article}

\usepackage{fullpage}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathpazo}
\usepackage[T1]{fontenc}
\usepackage[full]{textcomp}
\usepackage[american]{babel}
\usepackage[varg]{pxfonts}
\usepackage{tgpagella}
\usepackage{lmodern}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{placeins}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,fit,positioning,svg.path}
\usepackage{tcolorbox}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{24,56,114}
\definecolor{linkgreen}{RGB}{0,92,86}
\definecolor{vermilion}{RGB}{154,49,24}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=OliveGreen,
  urlcolor=blue,
  pdftitle={Counting Paths in Logarithmic Space under Bounded Reach Ambiguity},
  pdfauthor={Kuan Cheng, Yinchen Liu, Ruiyang Wu},
  pdfsubject={Computational complexity and directed reachability},
  pdfkeywords={ReachFewL, ReachUL, logspace, path counting, directed acyclic graphs}
}

\allowdisplaybreaks
\renewcommand{\le}{\leqslant}

\renewcommand{\ge}{\geqslant}
\let\epsilon\varepsilon

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{leftmargin=*,itemsep=2pt,topsep=4pt,parsep=0pt}
\setlist[enumerate]{label=\textup{(\roman*)}}

\newtcolorbox{aidisclosure}{
  colback=white,
  colframe=black,
  boxrule=0.4pt,
  sharp corners,
  boxsep=0pt,
  left=6pt,
  right=6pt,
  top=6pt,
  bottom=6pt,
  fontupper=\footnotesize,
  before skip=24pt,
  after skip=12pt,
  before upper={%
    \setlength{\parindent}{0pt}%
    \setlength{\parskip}{0.5\baselineskip}%
    \textbf{AI disclosure.}\enspace
  }
}

\newcommand{\Lclass}{\mathsf{L}}
\newcommand{\NL}{\mathsf{NL}}
\newcommand{\UL}{\mathsf{UL}}
\newcommand{\RU}{\mathsf{ReachUL}}
\newcommand{\RF}{\mathsf{ReachFewL}}
\newcommand{\StUL}{\mathsf{StUL}}
\newcommand{\ST}{\mathsf{STCON}_{\mathrm{sf}}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}
\newcommand{\reach}{\rightsquigarrow}
\newcommand{\eps}{\varepsilon}
\newcommand{\Int}{\mathcal I}
\newcommand{\Scan}{\mathsf{Scan}}
\newcommand{\Tab}{\mathsf{Table}}
\newcommand{\Rot}{\mathsf{Rot}}
\newcommand{\Mark}{\mathcal M}
\newcommand{\End}{\operatorname{end}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\pos}[1]{(#1)_{+}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\definecolor{orcidlogocol}{HTML}{A6CE39}
\newcommand{\orcidicon}{%
  \begin{tikzpicture}[yscale=-1, transform shape, scale=0.036, baseline={([yshift=0.35ex]current bounding box.south)}]
    \fill[orcidlogocol] svg{M256,128c0,70.7-57.3,128-128,128C57.3,256,0,198.7,0,128C0,57.3,57.3,0,128,0C198.7,0,256,57.3,256,128z};
    \fill[white] svg{M86.3,186.2H70.9V79.1h15.4v48.4V186.2z};
    \fill[white] svg{M108.9,79.1h41.6c39.6,0,57,28.3,57,53.6c0,27.5-21.5,53.6-56.8,53.6h-41.8V79.1z M124.3,172.4h24.5c34.9,0,42.9-26.5,42.9-39.7c0-21.5-13.7-39.7-43.7-39.7h-23.7V172.4z};
    \fill[white] svg{M88.7,56.8c0,5.5-4.5,10.1-10.1,10.1c-5.6,0-10.1-4.6-10.1-10.1c0-5.6,4.5-10.1,10.1-10.1C84.2,46.7,88.7,51.3,88.7,56.8z};
  \end{tikzpicture}%
}
\newcommand{\orcid}[1]{\,\href{https://orcid.org/#1}{\orcidicon}}

\title{Counting Paths in Logarithmic Space\\
under Bounded Reach Ambiguity}

\author{
  \setlength{\tabcolsep}{16pt}
  \begin{tabular}{@{}ccc@{}}
    Kuan Cheng\orcid{0000-0002-8972-1749}\thanks{CFCS, School of Computer Science, Peking University. \href{mailto:ckkcdh@pku.edu.cn}{\texttt{ckkcdh@pku.edu.cn}}.} &
    Yinchen Liu\orcid{0009-0006-1571-3400}\thanks{Institute for Interdisciplinary Information Sciences, Tsinghua University. \href{mailto:liuyinch23@mails.tsinghua.edu.cn}{\texttt{liuyinch23@mails.tsinghua.edu.cn}}.} &
    Ruiyang Wu\orcid{0009-0009-5613-3631}\thanks{CFCS, School of Computer Science, Peking University. \href{mailto:wuruiyang@stu.pku.edu.cn}{\texttt{wuruiyang@stu.pku.edu.cn}}.}\\[4pt]
    {\small Peking University} &
    {\small Tsinghua University} &
    {\small Peking University}
  \end{tabular}
}
\date{}

\begin{document}
\pagenumbering{gobble}
\hypersetup{pageanchor=false}

\maketitle

\begin{abstract}
In a directed acyclic multigraph with $N$ vertices and $E$ edges, let
$G(s)$ count all paths starting at $s$, including the empty path.
For any integer $M\ge 1$, we compute $\min\{M,G(s)\}$ deterministically in
$O(\log(N+E+M))$ space. If $G(s)\le M$, we also count the paths from $s$ to
a specified target exactly in the same space. Thus, if at most polynomially many
paths lead from $s$ to each vertex, the target count is computable in
deterministic logarithmic space. In particular, $\RF=\Lclass$.

We group path prefixes into blocks, assign each block a level, and form a
frontier of exits leaving each block. An exit that advances $d$ levels has an
$O(d)$-bit address. We show that both a sequence of addresses and the
workspace needed to decode it fit in logarithmic space for polynomial $M$.
We also give a sufficient condition for exact capped $s$--$t$ path counting
when the numbers of paths leaving $s$ and entering $t$ are both large; the
condition measures errors in predictions of reachability from $s$ and to $t$.
\end{abstract}

\begin{aidisclosure}
Following the recent proof of $\mathsf{BPL}=\Lclass$~\cite{OAI}, the contributors actively explored applying techniques from $\mathsf{BPL}=\Lclass$ to the FewPath problem, starting from the goal of dequantizing the $\mathsf{BQL}$ algorithm of Apers and Edenhofer~\cite{AE}. On December 12, 2026, we obtained this proof using GPT Astra 6.3, establishing $\RF=\RU=\Lclass$ together with capped and exact path-counting results (e.g., Theorem~\ref{thm:main}) and an extension to imperfect reachability predictions (Theorem~\ref{thm:color}). The current manuscript is almost completely generated by GPT Astra 6.3. We are actively checking, understanding, and rewriting the proof to make the arguments more transparent and accessible. We also hope that this technique will in turn contribute to a better understanding of $\mathsf{BPL}=\Lclass$.
\end{aidisclosure}

\clearpage
\begingroup
\small
\tableofcontents
\clearpage
\endgroup
\pagenumbering{arabic}
\hypersetup{pageanchor=true}

\section{Introduction}\label{sec:intro}

Suppose that every vertex reachable from a source $s$ in a directed acyclic
graph has a unique path from $s$, so that the reachable subgraph is a rooted
tree. Even in this setting, traversing the reachable subgraph in logarithmic
space is nontrivial: at a vertex with two incoming edges, only one parent is
reachable, so a traversal that forgets how it arrived may have to solve
another instance of directed reachability just to backtrack.

We study the more general setting in which many paths can lead to the same
vertex. The key is to give a short description of the choices made along a
path, even when the path itself is long. We obtain a deterministic logspace
algorithm that counts paths and detects when their total number exceeds a
prescribed bound.

\subsection{Main results}\label{sec:results}

Let $D$ be a directed acyclic multigraph (DAG) with vertex set $V=[N]$ and
$E$ edges. Paths distinguish parallel edges and include the empty path at
each vertex. Write $P_D(x,y)$ for the number of paths from $x$ to $y$.
The \emph{volume} at $x$ is
\begin{equation}\label{eq:volume}
 G_D(x)=\sum_{y\in V}P_D(x,y)=1+\sum_{e:x\to y}G_D(y).
\end{equation}
The term $1$ counts the choice to stop at $x$. We omit the subscript when
the graph is clear. All logarithms are to base two.

\begin{theorem}[Capped counting]\label{thm:main}
Given $D$, a source $s$, and an integer $M\ge1$, a deterministic algorithm
computes $\min\{M,G(s)\}$ in $O(\log(N+E+M))$ work space. If $G(s)\le M$,
it computes $P_D(s,t)$ exactly for any given $t$ in the same space.
\end{theorem}

The first assertion holds on every DAG. Running it with cap $M+1$
distinguishes $G(s)=M$ from $G(s)>M$. If $P_D(s,v)\le p$ for every $v$,
then $G(s)\le Np$, so we may use $M=Np$ for exact counting. We need no
bounds on paths starting at vertices unreachable from $s$.

The \emph{reach ambiguity} of a nondeterministic machine on an input is the
largest number of computation paths from its initial configuration to any
one configuration. The classes $\RU$ and $\RF$ restrict this number to one
and to a polynomial in the input length, respectively
\cite{BJLR,BHS}. Strong unambiguity ($\StUL$) requires at most one path
between each ordered pair of configurations. The class $\UL$ restricts
only the number of accepting computations.

For a directed graph, possibly with cycles, let $\ST$ consist of the tuples
$(D,s,t,1^p)$ for which $t$ is reachable from $s$ and at most $p$ walks
join each ordered pair of vertices \cite[Theorem~4]{AE}. We count the
empty walk and take $p\ge1$. Membership requires checking the bound.

\begin{corollary}\label{cor:classes}
$\Lclass=\RU=\RF$. In particular, $\StUL\subseteq\Lclass$ and
$\ST\in\Lclass$.
\end{corollary}

We prove Corollary~\ref{cor:classes} in Section~\ref{sec:classes}. A second
application (Section~\ref{sec:color}) concerns graphs in which exponentially
many paths can start at $s$ and exponentially many can end at $t$. Given a
two-coloring of the vertices predicting, for each vertex, either that it is
reachable from $s$ or that it can reach $t$, we compute an upper bound on the
capped $s$--$t$ path count for every coloring. A bound on the number of paths
passing through prediction errors makes this upper bound exact
(Theorem~\ref{thm:color}). Taking a minimum lets us use a family containing
just one sufficiently accurate coloring.

\subsection{Related work}\label{sec:related}

Buntrock, Jenner, Lange, and Rossmanith \cite{BJLR} distinguished several
notions of unambiguity in logarithmic space. Buntrock, Hemachandra, and
Siefkes \cite{BHS} studied polynomial reach ambiguity. Allender and Lange
\cite{AL} simulated reach-unambiguous computations in deterministic
$O(\log^2 n/\log\log n)$ space. Garvin, Stolee, Tewari, and Vinodchandran
\cite{GSTV} proved $\RF=\RU$ and obtained the same space bound for
reachability under the single-source path bound. Corollary~\ref{cor:classes}
answers Allender's question about improving this space bound even for
$\StUL$ \cite[Open Question~5]{All}.

Hoza \cite{Hoza} derives $\NL=\UL$ using isolation and the method of
Reinhardt and Allender \cite{RA}. A unique minimum-weight accepting path
is compatible with exponential reach ambiguity.

Pavan, Tewari, and Vinodchandran \cite{PTV} gave an unambiguous logspace
transducer for counting under the single-source bound. Apers and Edenhofer
\cite{AE} gave quantum logspace algorithms for counting under bounds at
both endpoints and for deciding $\ST$. Cheng and Wu
\cite[Appendix~D, Proposition~3]{CW} proved
$\ST\in\mathsf{LogDCFL}\subseteq\mathsf{SC}^2$ by traversing the tree of
walks from each source with a deterministic auxiliary pushdown automaton.
Asadulaev \cite[Appendix~B]{Asa} also studied validation of walk bounds
using an auxiliary stack. Our block encoding removes the need for this stack
and yields $\ST\in\Lclass$ (Corollary~\ref{cor:classes}).

On December 14, 2026, William Hoza posted three AI-generated notes
elicited jointly with Richard Peng \cite{HP}. The last \cite{Prefix}
proposes a proof of $\Lclass=\RU=\RF$ via deterministic reachability
in bounded-degree DAGs with at most $p$ paths from $s$ to each vertex.
Both proofs use short path descriptions. Their note eliminates vertices
in phases and uses the gap between the departure label at an edge's tail
and the arrival label at its head to bound the edge's encoding length.
We group path prefixes into blocks and encode each exit in $O(d)$ bits
if it advances $d$ levels. Their note uses the path bound to show that
each discarded vertex represents an original vertex unreachable from $s$;
in our traversal, discarding an overflowing branch certifies $G(s)>M$, so
capped counting requires no such promise.

\subsection{Proof overview}\label{sec:overview}

Unfold $D$ at $s$ into a tree whose nodes are paths. A node with many
children may still have just one child with a large subtree. For example,
on a chain with one extra leaf at each vertex, writing a bit at every fork
costs linear space even though the tree has linear size. If we knew the
subtree sizes, a single rank would specify any node, but computing these
sizes is itself the counting problem.

Instead, we group nodes into prefix-closed blocks assigned to integer levels.
Each block accounts for the paths that stop inside it and has a frontier of
exits corresponding to the first steps leaving it. An exit of class $d\ge 1$
advances $d$ levels and is encoded by an $O(d)$-bit address. With only
$O(\log(N+E+M))$ levels in total, an entire sequence of exit addresses fits
in the desired space. Section~\ref{sec:reduction} gives this reduction
(reducing Theorem~\ref{thm:main} to Theorem~\ref{thm:access}).

When we move from level $m-1$ to level $m$, an existing exit's remaining
level advance decreases by one. Eventually it must be encoded more succinctly,
assigned a later destination level, or absorbed into the block. Grouping
exits by tail and head, we observe that having many exits at a single tail
certifies many disjoint subtrees (and hence large volume), whereas having many
exits at a single head makes a reverse address expensive, though only few
heads can be heavy in this sense. We allow those exceptional heads to remain
eligible as starting vertices of blocks at later levels.

A chain presents a separate difficulty: every tail and every head can have
only a single exit. Stopping after every two steps keeps local decoding
simple, yet almost every vertex of a chain can then serve as a stopping point.
To account for this, we introduce a geometric length scale called a
\emph{grade}. Taking two steps allows the grade to increase by one, while our
upper bound on the number of eligible vertices increases with grade, so these
stopping points fit within the bound. Since paths in an $N$-vertex DAG have
length at most $N-1$, only $O(\log N)$ grades are needed.
Sections~\ref{sec:blocks} and~\ref{sec:analysis} carry out this construction
and its analysis (Theorem~\ref{thm:invariants}).

Finally, decoding an exit address may require logarithmically many nested
recursive calls, so saving a vertex at each call would exceed logarithmic
space. Instead, all calls share a single vertex register and undo their moves
using inverse edge numbers, while a potential function on the query parameters
bounds all remaining information saved across calls (Section~\ref{sec:access}).
This part of the proof adapts the sparsification and space accounting of
\cite{OAI}. Appendix~\ref{sec:landmarks} gives an alternative construction
using local minima in place of grades.

\section{From path counting to short descriptions}\label{sec:reduction}

For $f:V\to\{0,1\}$, set
\[
 U_f(x)=\sum_{\pi\text{ starting at }x} f(\End(\pi)),
\]
where $\End(\pi)$ is the last vertex of $\pi$. We use $f=1$ for the
volume and $f=\ind{\{t\}}$ for the target count. Write $|\pi|$ for
the length of $\pi$ and $x\reach y$ for reachability, allowing $x=y$.

\subsection{Block systems and the block identity}\label{sec:block-id}

The path tree $T_x$ has one node for each path from $x$. Its root is the
empty path $\eps$, and each child extends its parent by one edge. We call
a node an \emph{occurrence} of its endpoint. A \emph{block} $F$ at $x$
consists of a prefix-closed set $\Int(F)$ of internal occurrences
containing $\eps$, together with the frontier $\partial F$ of children
of $\Int(F)$ outside $\Int(F)$. An internal occurrence may be a leaf of
$T_x$.

Every path either stops inside the block or has a unique first frontier
prefix (Figure~\ref{fig:block-system}, left). Consequently,
\begin{equation}\label{eq:identity}
 U_f(x)=
 \underbrace{\sum_{\pi\in\Int(F)}f(\End(\pi))}_{\text{paths stopping in }F}
 +\underbrace{\sum_{\pi\in\partial F}U_f(\End(\pi))}_{\text{paths leaving }F}.
\end{equation}
Inserting a block at a frontier occurrence $\pi$ expands just its
summand by \eqref{eq:identity}. All paths of the inserted block acquire
the prefix $\pi$. This interpretation of selective shortcutting
\cite[Section~4]{OAI} keeps two occurrences of the same vertex distinct.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\small]
\begin{scope}[xshift=0cm]
  \draw[draw=linkblue!50,fill=linkblue!6,rounded corners=6pt]
    (0.4,1.25) -- (2.7,3.15) -- (5.0,1.25) -- cycle;
  \node[font=\footnotesize,text=linkblue] at (2.7,1.98) {$\Int(F)$};

  \coordinate (r) at (2.7,2.85);
  \coordinate (a1) at (1.8,2.10);
  \coordinate (a2) at (3.6,2.10);
  \coordinate (b1) at (1.15,1.45);
  \coordinate (b2) at (2.3,1.45);
  \coordinate (b3) at (3.95,1.45);

  \coordinate (f1) at (0.7,0.65);
  \coordinate (f2) at (1.7,0.65);
  \coordinate (f3) at (3.45,0.65);
  \coordinate (f4) at (4.45,0.65);

  \draw[linkblue!85] (r)--(a1) (r)--(a2) (a1)--(b1) (a1)--(b2) (a2)--(b3);
  \draw[linkgreen] (b1)--(f1) (b2)--(f2) (b3)--(f3) (b3)--(f4);

  \foreach \p in {r,a1,a2,b1,b2,b3} \fill[linkblue] (\p) circle(2.2pt);
  \node[above=4pt] at (2.7,3.15) {$\eps$ (root $x$)};

  \foreach \p in {f1,f2,f3,f4} \draw[linkgreen,fill=white] (\p) circle(2.6pt);
  \node[below] at (f1) {$\pi_1$};
  \node[below] at (f2) {$\pi_2$};
  \node[below,text=linkgreen] at (f3) {$\pi$};
  \node[below] at (f4) {$\pi_4$};

  \draw[dashed,draw=linkgreen!80,rounded corners=3pt]
    (2.98,0.02) rectangle (3.95,0.92);
  \node[font=\footnotesize,text=linkgreen,align=center] at (2.7,-0.38)
    {frontier $\partial F$ (exits)};
\end{scope}

\begin{scope}[xshift=6.6cm]
  \foreach \x/\lbl in {0/$1$, 2.2/$m$, 5.4/$m+d$, 7.7/$b$}{
    \draw[draw=linkblue!35,fill=linkblue!4,rounded corners=3pt]
      (\x-0.58,0.35) rectangle (\x+0.58,2.90);
    \node[above=2pt,font=\footnotesize] at (\x,2.90) {level \lbl};
  }
  \node at (1.1,1.65) {$\cdots$};
  \node at (6.55,1.65) {$\cdots$};

  \fill[linkblue] (0,2.05) circle(2.5pt) node[below,font=\footnotesize] {$(1,s)$};
  \fill[linkblue] (2.2,1.95) circle(2.5pt) node[below,font=\footnotesize] {$(m,x)$};
  \fill[linkblue] (5.4,2.05) circle(2.5pt) node[below,font=\footnotesize] {$(m+d,y)$};
  \fill[vermilion] (2.2,0.92) circle(2.5pt) node[below,font=\footnotesize,text=vermilion] {overflow};

  \draw[->,linkblue!70,dashed] (0.10,2.05) to[bend left=10] (2.08,1.98);
  \draw[->,linkgreen,very thick] (2.30,1.98) to[bend left=18]
    node[above=2pt,font=\scriptsize,text=linkgreen,fill=white,inner sep=1.5pt]
      {class $d$, $O(d)$-bit address}
    (5.30,2.06);
  \draw[->,linkblue!70,dashed] (5.50,2.05) to[bend left=10] (7.10,1.85);

  \node[font=\footnotesize,align=center] at (3.85,-0.38)
    {strictly increasing levels ($H^b=0$, total code length $O(b)$)};
\end{scope}
\end{tikzpicture}
\caption{Left: a block $F$ at $x$ partitions paths in $T_x$ into internal
occurrences $\Int(F)$ (filled circles) and frontier exits $\partial F$ (open
circles); inserting a block at $\pi$ expands $U_f(\End(\pi))$ while keeping
distinct occurrences separate. Right: in a system of blocks
(Definition~\ref{def:system}), each class-$d$ exit advances $d$ levels and is
addressed in $O(d)$ bits.}
\label{fig:block-system}
\end{figure}

\begin{definition}[System of blocks]\label{def:system}
Fix $b\ge1$ and sets $Y_m\subseteq V$ for $1\le m\le b$, with $Y_1=V$.
Call $u=(m,x)$ with $x\in Y_m$ a \emph{state} at \emph{level} $m$.
At each state $u=(m,x)$, the system supplies one of the following.
\begin{enumerate}
\item A block $F_u$ at $x$. Each frontier occurrence $\pi\in\partial F_u$ is
an \emph{exit} of some class $d\ge1$, and its destination $(m+d,\End(\pi))$
must be a state.
\item An overflow report, which is allowed only if $G(x)>M$.
\end{enumerate}
\end{definition}

When $u$ is assigned a block $F_u$, define its \emph{reward} $r_f(u)$ to be
the first sum in \eqref{eq:identity}, and let $H(u,v)$ count the exits of
$F_u$ with destination $v$. At an overflow state set $r_f(u)=M$ and
$H(u,\cdot)=0$. The level increases along every transition, so $H^b=0$.
The solution of $z=r_f+Hz$ is therefore
\begin{equation}\label{eq:finite}
 z=\sum_{i=0}^{b-1}H^i r_f .
\end{equation}
Equivalently, $b$ steps of Richardson iteration \cite{Bin} from $z_0=0$ with
$z_{i+1}=r_f+Hz_i$ give the exact solution.

\begin{lemma}\label{lem:coordinate}
At $u_0=(1,s)$, we have $\min\{M,z(u_0)\}=\min\{M,G(s)\}$ for $f=1$.
For $f=\ind{\{t\}}$ and $G(s)\le M$, we have $z(u_0)=P_D(s,t)$.
\end{lemma}
\begin{proof}
If no overflow state is reachable from $u_0$, backward induction on the level
using \eqref{eq:identity} gives $z(m,x)=U_f(x)$ at every reachable state.
Otherwise, concatenating exits gives a path from $s$ to some $x$ with
$G(x)>M$. Prepending it to paths from $x$ gives $G(s)\ge G(x)$. The corresponding
term in \eqref{eq:finite} contributes at least $M$, and all terms are
nonnegative.
\end{proof}

\subsection{Directed rotations and reduction to block access}\label{sec:access-reduction}

To access the input graph in small space, we use the directed rotation model
of \cite{RTV}. Number the outgoing edges at each vertex by distinct $\rho$-bit
strings, and do the same independently for incoming edges, where $\rho\ge1$.
For an edge numbered $c$ at its tail and $c'$ at its head, the
\emph{rotation} is the in-place operation
\begin{equation}\label{eq:rot}
 (x,c)\longleftrightarrow(y,c').
\end{equation}
An unused number fails without changing either register. We call the
vertex register the \emph{cursor}. An inverse rotation using the returned
number restores the original pair.

Put
\[
 B=\rho+\ceil{\log(N+M+2)}.
\]
For an explicit edge list, use the edge index at both ends and take
$\rho=\ceil{\log(E+2)}$. An input scan implements a rotation in $O(B)$
bits, including head positions. For an implicitly given graph we charge
the space for one active input operation separately; it finishes before
another input operation starts.

\begin{theorem}[Block access]\label{thm:access}
There is a system as in Definition~\ref{def:system} with $b=O(B)$ and an
absolute integer $C$ with the following properties.
\begin{enumerate}
\item At a state $u$ we can report overflow or add $r_f(u)$ to an
accumulator capped at $M$. On overflow the accumulator may be discarded.
\item At any state with a block, each class-$d$ exit has a distinct
address $c\in\{0,1\}^{Cd}$. Given $(d,c)$, we can move to the destination
or reject an unused address.
\end{enumerate}
Both operations use $O(B)$ work bits in addition to input access.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:access}]
Expand \eqref{eq:finite} into sequences of exits from $u_0$. Each sequence
contributes the reward at its final state once; in particular, parallel
exits contribute separately. Encode $(d,c)$ as $1^{d-1}0c$. A sequence
ending at level $m$ has length exactly $(C+1)(m-1)$.

Enumerate all binary strings of length at most $(C+1)(b-1)$ in order of
length, starting with the empty string. For each string, start at $u_0$,
parse the successive addresses, and follow them. Discard the string if
it is malformed or any move fails. Add only the reward at the end of a
successful traversal. Every proper prefix ending at a state has already
been tried as a shorter string, so we never request an exit from a state
whose overflow status is unknown. On overflow, return $M$ immediately.

Every sequence is counted once. Nonnegativity lets us cap all partial
sums at $M$. Lemma~\ref{lem:coordinate} proves correctness, and the
string, current state, accumulator, and decoder together use $O(B)$ bits.
\end{proof}

\section{Constructing the blocks}\label{sec:blocks}

We construct a larger family of blocks than we ultimately use. Each block is
indexed by three nonnegative integers: a \emph{level} $m$ controlling how many
transitions remain, a \emph{band} $j$ controlling the volume needed to justify
discarding a subtree, and a \emph{grade} $g$ measuring path length on the scale
$\lambda_g=(3/2)^g$. The algorithm manipulates only integer indices; the real
numbers $\lambda_g$ appear only in the analysis. Table~\ref{tab:params}
summarizes the notation and thresholds used throughout Sections~\ref{sec:blocks}
and~\ref{sec:analysis}.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Symbol & Definition & Role in construction / analysis \\
\midrule
$(m,j)$, $g$ & cell $(m,j)\in\mathbb Z_{\ge0}^2$, grade $g\ge0$ & level $m$, band $j$, path-length scale $\lambda_g=(3/2)^g$ \\
$w_a,\ \delta,\ k$ & $w_a=2^{\nu_2(a)}$, $0\le\delta\le5w_a$, $k=\max\{1,\delta\}$ & dyadic inspection schedule and width \\
$2^k,\ T_k$ & row cap $2^k$, column cap $T_k=2^{32(k+2)}$ & row overflow (pruning) and heavy-column renewal \\
$D_{m,j}^g$ & $N 2^{\rho-m+3j/2+32g}$ & upper bound on $|X_{m,j}^g|$ (Lemma~\ref{lem:density}) \\
$\mu(x),\ \alpha_{m,j}$ & $\mu(x)=16\log G(x)$, $\alpha_{m,j}=2j-m$ & log-volume invariant and scan lower bound \\
$L,\ J,\ b$ & $L=2(B+1)$, $J=84L$, $b=160L$ & top-level parameters ($Y_m=X_{m,J}^L$, $Y_b=\varnothing$) \\
\bottomrule
\end{tabular*}
\caption{Summary of indices, thresholds, and parameters in the block construction.}
\label{tab:params}
\end{table}

Call $(m,j)$ a \emph{cell}. We construct cells inductively in order of
increasing $m$, and then increasing $j$ within each level; all grades of a cell
are defined together. At each cell $(m,j)$ and grade $g\ge0$, we define:
\begin{enumerate}
\item a set $X_{m,j}^g\subseteq V$ of \emph{eligible} vertices;
\item for each $x\in X_{m,j}^g$, a block $F_{m,j}^g(x)$ whose frontier
occurrences are partitioned into \emph{exits} and \emph{pruned} occurrences
(whose continuations are discarded), where each exit $\pi$ has \emph{tail} $x$,
\emph{head} $\End(\pi)$, an integer \emph{class} $d\ge1$, and an \emph{output
grade} $z\ge0$;
\item for each $x\in V$ and integer $p\ge0$, a Boolean predicate
$\Scan_{m,j}^g(x,p)$ that rejects whenever $x\notin X_{m,j}^g$.
\end{enumerate}
A block is \emph{complete} if it contains no pruned occurrences. By convention,
$X_{m,j}^g=\varnothing$ and $\Scan_{m,j}^g(x,p)$ rejects whenever $j<0$ or
$g<0$. The final system in Section~\ref{sec:analysis} will use only complete
blocks at a single band and input grade.

At level $m=0$, for all $j,g\ge0$, set $X_{0,j}^g=V$. For every $x\in V$, the
block $F_{0,j}^g(x)$ has only the root $\eps$ as an internal occurrence, no
pruned occurrences, and one exit for every outgoing edge from $x$, with
\begin{equation}\label{eq:base}
 d=\rho+\floor{j/2},\qquad z=0.
\end{equation}
In particular, the class is large enough to encode an input edge number. Define
$\Scan_{0,j}^g(x,p)$ to accept for all $x\in V$ and $p\ge0$.

Now fix a cell $(m,j)$ with $m>0$ and $j\ge0$, and assume inductively that all
sets $X_{m',j'}^g$, blocks $F_{m',j'}^g(v)$, and predicates
$\Scan_{m',j'}^g(v,p)$ have been defined for every earlier cell $(m',j')$
(that is, with $m'<m$, or with $m'=m$ and $j'<j$) and all $g,p\ge0$.

\subsection{Inspection tables and exit classification}\label{sec:tables}

We first classify exits from level $a-1$ to level $a>0$ for any $a\le m$ and
band $j$. An exit of class $\delta+1$ at level $a-1$ has remaining advance
$\delta$ at level $a$. We inspect only offsets satisfying
\begin{equation}\label{eq:schedule}
 0\le\delta\le5w_a,\qquad
 w_a=2^{\nu_2(a)},\qquad k=\max\{1,\delta\},
\end{equation}
where $\nu_2(a)$ is the largest integer $i$ for which $2^i$ divides $a$. We
call $k$ the \emph{width} of the inspection. The dyadic schedule will keep both
long chains of uninspected exits (Lemma~\ref{lem:trace}) and nested query
widths (Lemma~\ref{lem:space}) under control.

Fix $a\le m$, $j\ge0$, an inspected offset $\delta$, and an input grade
$g\ge0$. Form a table whose rows are indexed by $v\in X_{a-1,j}^g$ and whose
columns are indexed by $y\in V$; its $(v,y)$ entry lists all class-$(\delta+1)$
exits of $F_{a-1,j}^g(v)$ with head $y$, with multiplicities. Apply the
following three tests in order.
\begin{enumerate}
\item A row containing at least $2^k$ exits \emph{overflows} and is discarded
when forming the column counts; all other rows \emph{survive}.
\item Let $n_g(y)$ be the number of surviving exits in column $y$. Column $y$
is \emph{heavy} if $n_g(y)\ge T_k$, where $T_k=2^{32(k+2)}$.
\item For a surviving exit with old output grade $z$, set
\begin{equation}\label{eq:h}
 h=\max\{z,g-2\}.
\end{equation}
Call the exit \emph{renewed} if its column is heavy or if $h\ge g+k$, and
\emph{light} otherwise.
\end{enumerate}
Thus every light exit belongs to a row of size less than $2^k$ and a column of
size less than $T_k$, and satisfies $-2\le h-g\le k-1$. In particular, when
$\delta=0$, each surviving row contains at most one exit and every light exit
satisfies $h\le g$.

\subsection{Marks, eligibility, and density bounds}\label{sec:marks}

Next, we define the eligible sets $X_{m,j}^q$ at level $m$.

\begin{definition}[Marks and eligibility]\label{def:marks}
At an inspection $(a,j,\delta)$ with $a>0$, the set of vertices \emph{marked}
at grade $q\ge0$ is
\begin{equation}\label{eq:mark}
 \Mark_{a,j,\delta}^q
 = X_{a-1,j}^{q-k}
 \ \cup\! \bigcup_{0\le g\le q-k}\!\{y:n_g(y)>0\}
 \ \cup\! \bigcup_{0\le g\le q+2}\!\{y:n_g(y)\ge T_k\}.
\end{equation}
This mark is \emph{in force} at precisely the levels $m$ satisfying
\begin{equation}\label{eq:delay}
 a+\delta<m\le a+10k .
\end{equation}
Let $\mathcal B_{m,j}^q$ be the union of $\Mark_{a,j,\delta}^q$ over all
inspections $(a,j,\delta)$ whose marks are in force at level $m$. Put
$X_{m,j}^q=V$ for $1\le m\le\rho$, and for $m>\rho$ define
\begin{equation}\label{eq:gate}
 X_{m,j}^q=X_{m-1,j}^q\cap
 \bigl(X_{m-1,j-1}^q\cup\mathcal B_{m,j}^q\bigr).
\end{equation}
\end{definition}

Since $a+\delta<m$ implies $a<m$ (and in fact $m-a\ge k$), the set
$\mathcal B_{m,j}^q$ depends only on blocks and eligible sets at levels
strictly below $m$ (Figure~\ref{fig:mark-window}). The three terms in
\eqref{eq:mark} preserve eligibility for heads produced by stopping after two
steps, by a large grade increase, and by a heavy column, respectively. The
delay $m-a\ge k$ in \eqref{eq:delay} ensures that reading a mark at level $m$
drops the level by at least the inspection width $k$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\small]
  \fill[linkblue!8] (1.6,0.0) rectangle (4.3,0.95);
  \fill[linkgreen!13] (4.3,0.0) rectangle (12.6,0.95);

  \draw[->] (-0.4,0) -- (13.4,0) node[right] {level};

  \foreach \x/\lbl in {0/$a-1$, 1.6/$a$, 4.3/$a+\delta$, 12.6/$a+10k$}{
    \draw (\x,-0.12) -- (\x,0.12);
    \node[below] at (\x,-0.14) {\lbl};
  }
  \draw[dashed,linkblue!70] (1.6,0) -- (1.6,0.95);
  \draw[dashed,linkgreen!80] (4.3,0) -- (4.3,0.95);
  \draw[dashed,linkgreen!80] (12.6,0) -- (12.6,0.95);

  \draw[->,linkblue] (0.05,0.48) -- node[above,font=\footnotesize] {read} (1.55,0.48);

  \node[font=\footnotesize,text=linkblue,align=center] at (2.95,0.48)
    {delay\\(inactive)};
  \node[font=\footnotesize,text=linkgreen,align=center] at (8.45,0.48)
    {mark $\Mark_{a,j,\delta}^q$ in force in $\mathcal B_{m,j}^q$\\($a+\delta < m \le a+10k$, so $m-a\ge k$)};

  \draw[->,vermilion,thick] (4.3,1.12) to[bend left=10]
    node[above,font=\footnotesize,text=vermilion]
    {if $y\in \Mark_{a,j,\delta}^q\cap X_{a+\delta,j}^q$, then $y$ persists in $X_{m,j}^q$ through $a+10k$}
    (12.6,1.12);
\end{tikzpicture}
\caption{Timeline of an inspection mark $\Mark_{a,j,\delta}^q$. The delay
window $(a,a+\delta]$ guarantees $m-a\ge k$ whenever the mark is queried at
level $m$, while the active window $(a+\delta,a+10k]$ preserves eligibility
through level $a+10k$ (Lemma~\ref{lem:mono}).}
\label{fig:mark-window}
\end{figure}

\begin{lemma}[Monotonicity and persistence]\label{lem:mono}
Eligibility decreases with level and increases with band and grade. For every
integer $u\ge0$,
\begin{equation}\label{eq:shift}
 X_{m,j}^g\subseteq X_{m+u,j+u}^g.
\end{equation}
If $y\in \Mark_{a,j,\delta}^q\cap X_{a+\delta,j}^q$, then
$y\in X_{a+10k,j}^q$.
\end{lemma}
\begin{proof}
The intersection in \eqref{eq:gate} gives monotonicity in $m$. We induct on
$m$. By monotonicity in the band at level $m-1$, every vertex in
$X_{m-1,j-1}^g$ passes \eqref{eq:gate}. This yields the unit shift
$X_{m-1,j-1}^g\subseteq X_{m,j}^g$, and hence also monotonicity in $j$, since
$X_{m,j-1}^g\subseteq X_{m-1,j-1}^g$. Each term in \eqref{eq:mark} grows with
$q$ (the first by induction), so eligibility increases with grade. Iterating
the unit shift gives \eqref{eq:shift}. Finally, a vertex in
$\Mark_{a,j,\delta}^q$ that is eligible at level $a+\delta$ passes
\eqref{eq:gate} at every subsequent level through $a+10k$.
\end{proof}

\begin{lemma}[Number of eligible vertices]\label{lem:density}
For all $m,j,g\ge0$,
\begin{equation}\label{eq:density}
 |X_{m,j}^g|\le D_{m,j}^g:=N2^{\rho-m+3j/2+32g}.
\end{equation}
\end{lemma}
\begin{proof}
Induct on $m$. The bound is immediate for $m\le\rho$. For $m>\rho$, the term
$X_{m-1,j-1}^g$ in \eqref{eq:gate} contributes at most
$D_{m-1,j-1}^g=D_{m,j}^g/\sqrt2$ (and zero when $j=0$).

Consider a mark $\Mark_{a,j,\delta}^q$ in force at level $m$. At each grade
$t$, every surviving row contributes at most $2^k-1$ exits; adding one entry
per eligible vertex accounts for the first set in \eqref{eq:mark}. Each heavy
column requires at least $T_k$ entries. Since
$\sum_{t=0}^{u}D_{a-1,j}^t\le 2D_{a-1,j}^u$ for $u\ge0$, summing over the grade
ranges in \eqref{eq:mark} gives
\begin{equation}\label{eq:incidence}
 |\Mark_{a,j,\delta}^q|
 \le 2^{k+1}D_{a-1,j}^q
       \left(2^{-32k}+\frac{2^{64}}{T_k}\right)
 \le 2^{-16k}D_{a,j}^q,
\end{equation}
where an empty grade range contributes zero. At most two values of $\delta$
have a given width $k$ (namely $\delta=0,1$ for $k=1$, and $\delta=k$ for
$k\ge2$). Writing $i=m-a$, the total fraction of $D_{m,j}^q$ contributed by all
marks in force at $(m,j,q)$ is at most
\[
 2\sum_{k\ge1}2^{-16k}\sum_{i=1}^{10k}2^i
 <4\sum_{k\ge1}2^{-6k}=\frac4{63}<1-\frac1{\sqrt2}.
\]
Adding the lower-band contribution completes the induction.
\end{proof}

\subsection{Block assembly and the scan predicate}\label{sec:rules}

We now construct the block $F_{m,j}^{g_0}(x)$ for each $g_0\ge0$ and
$x\in X_{m,j}^{g_0}$. The block is assembled from earlier blocks, which we call
its \emph{immediate constituents}, each assigned an integer \emph{width}. The
construction visits at most two positions $(v,g)$: it begins at the \emph{first
position} $(v,g)=(x,g_0)$, and may take one step along a light exit with
$\delta=0$ to a \emph{second position} $(v,g)=(y,h)$.

At each visited position $(v,g)$, include $F_{m-1,j}^g(v)$ as an immediate
constituent of width $0$, keeping its internal occurrences and its previously
pruned occurrences. (At the first position $x\in X_{m-1,j}^{g_0}$ by
Lemma~\ref{lem:mono}; Theorem~\ref{thm:invariants} verifies that a second
position also satisfies $v\in X_{m-1,j}^g$.) Apply the first applicable rule in
Table~\ref{tab:rules} to each old exit $\pi$ of $F_{m-1,j}^g(v)$ of class
$\delta+1$, head $y$, and output grade $z$, using the inspection tables at
level $a=m$. For a light exit with $\delta>0$, evaluate the insertion test
\begin{equation}\label{eq:insert}
 \Scan_{m,j-2k}^{h}(y,2k),
\end{equation}
which queries only the strictly earlier cell $(m,j-2k)$ (and therefore rejects
whenever $j-2k<0$ or $y\notin X_{m,j-2k}^h$).

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Rule & First applicable condition & New class & Output grade\\
\midrule
Inherit & $\delta>5w_m$ & $\delta$ & $z$\\
Prune & The row overflows & --- & ---\\
Renew & $n_g(y)\ge T_k$ or $h\ge g+k$ & $10k$ & $h$\\
Follow & $\delta=0$ at the first position & --- & ---\\
Stop & $\delta=0$ at the second position & $10$ & $h+1$\\
Retain & $\delta>0$ and \eqref{eq:insert} fails & $k$ & $h$\\
Substitute & $\delta>0$ and \eqref{eq:insert} passes & $k+d_c$ & $z_c$\\
\bottomrule
\end{tabular*}
\caption{Rules applied to an old exit $\pi$ of class $\delta+1$, head $y$, and
output grade $z$ at position $(v,g)$ during the construction of
$F_{m,j}^{g_0}(x)$. Under Substitute, inserting $F_{m,j-2k}^h(y)$ produces one
new exit for each of its exits of class $d_c$ and output grade $z_c$.}
\label{tab:rules}
\end{table}

Specifically, the seven rules act on $\pi$ as follows (see
Figure~\ref{fig:expansion}). Under \emph{Prune}, we record that the
construction prunes a row of width $k$, and $\pi$ stays on the frontier as a
pruned occurrence. Under \emph{Follow}, $\pi$ becomes an internal occurrence
and we move to the second position $(y,h)$, repeating the procedure above and
prefixing every resulting occurrence by $\pi$; at most one follow step can
occur, because a surviving row for $\delta=0$ has size at most one. Under
\emph{Substitute}, we insert $F_{m,j-2k}^{h}(y)$ at $\pi$ as an immediate
constituent of width $k$, prefixing all of its occurrences by $\pi$, keeping
its internal and pruned occurrences, and promoting each of its exits of class
$d_c$ and output grade $z_c$ to a new exit of class $k+d_c$ and output grade
$z_c$. Under \emph{Inherit}, \emph{Renew}, \emph{Stop}, or \emph{Retain}, the
occurrence $\pi$ remains an exit of $F_{m,j}^{g_0}(x)$ with the new class and
output grade given in Table~\ref{tab:rules}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\small]
\foreach \a/\b in {0/0,4.3/0,8.5/-1.65}{
 \draw[draw=linkblue!60,fill=linkblue!4,rounded corners=2pt]
  (\a-.6,\b-.38) rectangle (\a+.6,\b+.38);
 \fill[linkblue] (\a,\b) circle(2pt);
}
\node[above] at (0,.43) {$F_{m-1,j}^{g_0}(x)$};
\node[above] at (4.3,.43) {$F_{m-1,j}^{g}(v)$};
\node[below] at (8.5,-2.08) {$F_{m,j-2k}^{h}(y)$};
\node[below left] at (0,0) {$x$};
\node[below left] at (4.3,0) {$v$};
\node[below left] at (8.5,-1.65) {$y$};
\draw[->,linkgreen] (.08,0)--node[above]{follow} (4.20,0);
\draw[->] (4.38,0)--node[above]{stop on the second step} (12.3,0);
\draw[->,linkgreen] (4.37,-.04)--node[below,sloped]{substitute} (8.4,-1.62);
\draw[->] (8.58,-1.65)--node[above]{child exit} (12.3,-1.65);
\draw (12.4,0) circle(2.5pt) (12.4,-1.65) circle(2.5pt);
\node[below] at (12.4,-.06) {class $10$};
\node[below] at (12.4,-1.71) {class $k+d_c$};
\end{tikzpicture}
\caption{Two exits with a common prefix. Each arrow represents a nonempty
path in the input DAG. The filled vertices are internal to the new block.
The two open circles are distinct frontier occurrences.}
\label{fig:expansion}
\end{figure}

With $F_{m,j}^{g_0}(x)$, its pruned rows, and its immediate constituents now
defined, we complete the inductive step at cell $(m,j)$ by defining the scan
predicate.

\begin{definition}[Scan]\label{def:scan}
For $m>0$, $j,g_0,p\ge0$, and $x\in V$, the test $\Scan_{m,j}^{g_0}(x,p)$
rejects if $x\notin X_{m,j}^{g_0}$, and accepts if $x\in X_{m,j}^{g_0}$ and
$p=0$. For $x\in X_{m,j}^{g_0}$ and $p>0$, it accepts if and only if both of
the following hold:
\begin{enumerate}
\item the construction of $F_{m,j}^{g_0}(x)$ prunes no row of width $k\le p$;
\item every immediate constituent of $F_{m,j}^{g_0}(x)$ of width $q\le p$
passes its own scan of width $p+q$, at the indices used when inserting it.
\end{enumerate}
\end{definition}

Every immediate constituent of $F_{m,j}^{g_0}(x)$ belongs to $(m-1,j)$ or
$(m,j-2k)$, so Definition~\ref{def:scan} depends only on strictly earlier
cells. Note that while the insertion test \eqref{eq:insert} checks a
substituted constituent of width $k$ at width $2k$, a later scan of the parent
at width $p\ge k$ checks that same constituent at width $p+k$.

\begin{example}\label{ex:chain}
Take $\rho=1$ and grade zero on the chain $x\to y\to z\to u$.
At $(1,1)$, the old exits from $(0,1)$ have class $1$ (so $\delta=0$); the
block rooted at $y$ follows the edge to $z$ and stops at $u$, producing a
class-$10$ exit of grade one. At $(1,3)$, the old edge $x\to y$ has class $2$
(so $\delta=1$ and $k=1$). The insertion test $\Scan_{1,1}^0(y,2)$ passes, so
$F_{1,3}^0(x)$ substitutes $F_{1,1}^0(y)$ and has a class-$11$ exit at $u$. If
instead we replace the two edges after $y$ by two parallel edges from $y$ to
$u$, then at $(1,1)$ the row at $y$ overflows and is pruned at width $1$. The
width-$2$ scan $\Scan_{1,1}^0(y,2)$ detects this pruning, so at $(1,3)$ the
edge $x\to y$ is retained as a class-$1$ exit.
\end{example}

\section{Analysis of the block construction}\label{sec:analysis}

We establish two guarantees for the construction of Section~\ref{sec:blocks}:
each exit leads to an eligible vertex at its destination level, and pruning at
the top band certifies large volume.

\subsection{Exit traces and inductive invariants}\label{sec:invariants}

We first bound the recursion history of an exit, which will also be used in the
encoding argument of Section~\ref{sec:access}. Trace a class-$d$ exit of
$F_{m,j}^{g_0}(x)$ backward through Table~\ref{tab:rules}. At each positive
level, record whether a follow step was taken and which rule produced the exit.
Inheritance continues the trace at $(m-1,j)$ with class $d+1$, while
substitution of width $k$ continues at $(m,j-2k)$ with class $d-k$. The trace
terminates at level zero or at a renewal, stop, or retention. At each stage it
follows a single continuing exit. For example, a class-$6$ exit at $(5,j)$ may
be inherited from class $7$ at $(4,j)$ and then traced through a width-$2$
substitution to class $5$ at $(4,j-4)$; if the trace terminates there by
retention, the parameters below satisfy $H_0=1$, $W=2$, and $e=5$, so
$H_0+W+e=8$.

\begin{lemma}[Trace bound]\label{lem:trace}
For a trace starting from an exit of class $d$, let $H_0$ be the number of
inheritances, $W$ the sum of the substitution widths, and $e$ the class at
termination. Then
\begin{equation}\label{eq:trace}
 H_0+W+e=d+2H_0\le2\max\{1,d-1\}.
\end{equation}
\end{lemma}
\begin{proof}
Tracking the class along the trace gives $e=d+H_0-W$, whence
$H_0+W+e=d+2H_0$. If $H_0=0$, the bound is immediate. Otherwise, let $v$ be the
largest power of two with $v\le H_0$. The first $v$ inheritances occur at
consecutive levels, one of which is divisible by $v$. At that level the current
class is at most $d+v-1$, since only inheritance increases the class. The
inheritance condition in Table~\ref{tab:rules} requires $d+v-1>5v$, so
$2H_0\le4v-2\le d-4$, establishing \eqref{eq:trace}.
\end{proof}

To state the inductive invariants, write
\[
 \mu(x)=16\log G(x),\qquad \alpha_{m,j}=2j-m,\qquad
 \lambda_i=(3/2)^i\quad(i\in\mathbb Z).
\]
Note that $\mu$ is nonincreasing along any path. Moreover, if $2^k$
incomparable path prefixes from $x$ end at vertices $y$ satisfying
$\mu(y)\ge u$, then their subtrees are disjoint, so $\mu(x)\ge u+16k$. The
algorithm never computes $\mu$.

\begin{theorem}[Exit and scan invariants]\label{thm:invariants}
For every cell $(m,j)$, grade $g_0\ge0$, and $x\in X_{m,j}^{g_0}$, the
construction produces a well-defined block $F_{m,j}^{g_0}(x)$ with the
following properties.
\begin{enumerate}
\item For every exit $\pi$ of class $d$ and output grade $z$, let
$y=\End(\pi)$ and $r=m+d$. There exists a band $0\le i\le j$ such that
\begin{align}
 y&\in X_{r,i}^z,&
 \mu(y)&\ge3i-j-r+1,&
 j-i&\le3\max\{1,d-1\}.\label{eq:witness}
\end{align}
Moreover, the output grade satisfies
\begin{equation}\label{eq:length}
 \lambda_z\le \lambda_{g_0}/2+|\pi|.
\end{equation}
\item A complete block passes every scan. If an incomplete block passes
a scan of width $p\ge0$, then
\begin{equation}\label{eq:miss}
 \mu(x)\ge\alpha_{m,j}+4(p+1).
\end{equation}
In particular, every incomplete block satisfies $\mu(x)\ge\alpha_{m,j}+4$.
\end{enumerate}
\end{theorem}

The witness band $i$ appears only in the proof. Its coefficient in
\eqref{eq:witness} is chosen so that increasing the destination level by $k$
and the ambient band by $2k$ can be offset by increasing $i$ by $k$, allowing
Lemma~\ref{lem:mono} to preserve eligibility.

\begin{proof}
We induct on cells $(m,j)$, simultaneously for all grades. At level $m=0$, take
$i=\floor{j/2}$. Then $r=d=\rho+i$, so \eqref{eq:shift} applied to $(\rho,0)$
gives $y\in X_{r,i}^0$. We also have $3i-j-r+1=2i-j-\rho+1\le0$ and
$j-i\le2d-1\le3\max\{1,d-1\}$. Every exit is a single input edge with $|\pi|=1$
and $z=0$, so \eqref{eq:length} holds, and the block is complete.

Now let $m>0$. At the initial position $(x,g_0)$, we have
$x\in X_{m,j}^{g_0}\subseteq X_{m-1,j}^{g_0}$ by Lemma~\ref{lem:mono}, so
$F_{m-1,j}^{g_0}(x)$ exists. Consider any old exit $\pi$ of $F_{m-1,j}^g(v)$
at a visited position $(v,g)$, with class $\delta+1$, head $y$, output grade
$z$, old destination level $r=m+\delta$, and inductive witness band $i$. By the
induction hypothesis and \eqref{eq:h},
\begin{equation}\label{eq:old}
 y\in X_{r,i}^z\subseteq X_{r,i}^h\subseteq X_{m,j}^h,\qquad
 \lambda_h\le\lambda_g/2+|\pi|,
\end{equation}
using $\lambda_{g-2}=(4/9)\lambda_g\le\lambda_g/2$. In particular, a follow
step reaches a second position $(y,h)$ with
$y\in X_{m,j}^h\subseteq X_{m-1,j}^h$ and $h\le g_0$, so $F_{m-1,j}^h(y)$ is
well-defined, and prepending the follow step preserves any length bound
\eqref{eq:length} proved at $(y,h)$. In an inspected row (even if it overflows),
$\max\{1,(\delta+1)-1\}=\max\{1,\delta\}=k$, so the inductive band-gap bound
gives $j-i\le 3k$, and hence
\begin{equation}\label{eq:oldmu}
 \mu(y)\ge 3i-j-(m+\delta)+1 = 2j-m+1-\delta-3(j-i)\ge 2j-m+1-10k.
\end{equation}

We next verify \eqref{eq:witness} (other than the band-gap bound) and
\eqref{eq:length} for each rule in Table~\ref{tab:rules} that produces an exit.
\begin{itemize}
\item \emph{Renewal.} Here $y\in X_{m+\delta,j}^h$ by \eqref{eq:old}. If
$h\ge g+k$, then $g\le h-k$ and $n_g(y)>0$; if the column is heavy, then
$g\le h+2$ and $n_g(y)\ge T_k$. In either case, \eqref{eq:mark} marks $y$ at
grade $h$, so persistence (Lemma~\ref{lem:mono}) gives $y\in X_{m+10k,j}^h$.
Choosing the new witness $i_{\mathrm{new}}=j$, the required bounds follow from
\eqref{eq:oldmu} and \eqref{eq:old}.

\item \emph{Stopping after two steps.} Let $h_0=g_0$, $h_1$, $h_2$ be the
grades at the first position, after the follow step, and after the stop step
(before the final $+1$), and let $\ell_1,\ell_2$ be the lengths of the two
steps. Both steps are light with $\delta=0$, so $h_0\ge h_1\ge h_2$. Applying
\eqref{eq:old} twice gives
\[
 \lambda_{h_0}/2+\ell_1+\ell_2
 \ge\lambda_{h_1}/2+\lambda_{h_2}
 \ge \tfrac32\lambda_{h_2}=\lambda_{h_2+1}.
\]
The final head $y$ belongs to $X_{m,j}^{h_2}\subseteq X_{m-1,j}^{h_2}$, so the
first term of \eqref{eq:mark} with $k=1$ marks $y$ at grade $h_2+1$. Since $y$
is already eligible at level $m$ and grade $h_2+1$, persistence gives
$y\in X_{m+10,j}^{h_2+1}$. Taking $i_{\mathrm{new}}=j$ and applying
\eqref{eq:oldmu} to the second step gives \eqref{eq:witness}.

\item \emph{Inheritance and retention.} Inheritance preserves the destination
level, witness band $i$, output grade, and length bound. For retention,
$r=m+k$ and the output grade is $h$, so \eqref{eq:length} follows from
\eqref{eq:old}. If $i>j-2k$, keep the witness $i$ (giving gap at most $2k-1$).
Otherwise $i\le j-2k$, so \eqref{eq:old} yields $y\in X_{m,j-2k}^h$. Because
the insertion test \eqref{eq:insert} failed at an eligible vertex, the block
$F_{m,j-2k}^h(y)$ is incomplete; it passes a width-$0$ scan, so induction
gives
\[
 \mu(y)\ge2(j-2k)-m+4>3(j-k)-j-r+1.
\]
Shifting eligibility by $k$ via \eqref{eq:shift} gives $y\in X_{r,j-k}^h$, so
we may take $i_{\mathrm{new}}=j-k$, with gap $k$.

\item \emph{Substitution.} Let a child exit $\sigma$ of $F_{m,j-2k}^h(y)$ have
witness $i_c$, output grade $z_c$, and destination level $r_c=m+d_c$. For the
composed exit $\pi\sigma$ of class $k+d_c$, take $i_{\mathrm{new}}=i_c+k$ at
level $r_{\mathrm{new}}=r_c+k$. Equation~\eqref{eq:shift} gives eligibility at
grade $z_c$, and
\[
 3(i_c+k)-j-(r_c+k)=3i_c-(j-2k)-r_c,
\]
preserving the volume lower bound. Combining the child's length bound with
\eqref{eq:old} yields
\[
 \lambda_{z_c}\le\lambda_h/2+|\sigma|
 \le\lambda_g/4+|\pi|/2+|\sigma|
 \le\lambda_g/2+|\pi\sigma|.
\]
\end{itemize}

Using these witness choices at every cell, we verify the band-gap bound in
\eqref{eq:witness}. At the termination of the exit's trace, the gap is at most
$2e-1$ (in the base and retention cases) or $0$ (for renewal and stopping).
Reading the trace backward, inheritance preserves the gap and each substitution
of width $k$ increases it by $k$. Hence, using $e=d+H_0-W$ and
Lemma~\ref{lem:trace},
\[
 j-i\le W+2e-1\le(H_0+W+e)+d-1
       \le3\max\{1,d-1\}.
\]
This completes the proof of part~(i).

We now prove part~(ii). The rules in Table~\ref{tab:rules} expand or relabel
disjoint frontier occurrences, so they define a valid block. A complete block
contains only complete constituents and no directly pruned rows, and therefore
passes every scan by induction. Now suppose an incomplete block
$F_{m,j}^{g_0}(x)$ passes a scan of width $p\ge0$. Set $\alpha=\alpha_{m,j}=2j-m$
and consider a pruned occurrence in $F_{m,j}^{g_0}(x)$, which must arise at a
visited position $(v,g)$ in one of three ways:
\begin{enumerate}
\item From an incomplete preceding block $F_{m-1,j}^g(v)$. This constituent has
width $0$, so it passes a scan of width $p$ (for $p=0$ this holds by
eligibility). Since $\alpha_{m-1,j}=\alpha+1$, induction gives
$\mu(v)\ge\alpha+1+4(p+1)$.
\item From a row of width $k$ pruned directly at $(v,g)$. Passing the width-$p$
scan forces $k>p$. The $2^k$ incomparable exits in the overflowing row together
with \eqref{eq:oldmu} give
$\mu(v)\ge\alpha+1-10k+16k\ge\alpha+4(p+1)$.
\item From an incomplete substituted block $F_{m,j-2k}^h(y)$ of width $k$. If
$k\le p$, this constituent passed a scan of width $p+k$; if $k>p$, it passed
the insertion test \eqref{eq:insert} of width $2k>p+k$. Either way it passed a
scan of width at least $p+k$. Since $\alpha_{m,j-2k}=\alpha-4k$, induction
gives $\mu(y)\ge\alpha-4k+4(p+k+1)=\alpha+4(p+1)$.
\end{enumerate}
Since $\mu$ cannot increase along paths, each bound propagates back to $x$,
proving \eqref{eq:miss}.
\end{proof}

\subsection{Parameter selection and the top-level system}\label{sec:params}

Fix the top-level parameters of the block system as
\begin{equation}\label{eq:params}
 L=2(B+1),\qquad J=84L,\qquad b=160L,\qquad Y_m=X_{m,J}^L.
\end{equation}
These choices ensure $2J-b+4>16B$ for the volume lower bound and
$N2^{\rho-b+3J/2+32L}<1$ for the density bound.

\begin{corollary}\label{cor:top}
At each state $(m,x)$ with $x\in Y_m$ and $1\le m\le b$, run
$\Scan_{m,J}^{L}(x,5b)$. On failure we have $G(x)>M$. On success,
$F_{m,J}^{L}(x)$ is complete and every class-$d$ exit ends at a vertex in
$Y_{m+d}$ with $m+d<b$.
\end{corollary}
\begin{proof}
Since $1\le\rho$, we have $Y_1=V$. Every inspected width at any level
$m\le b$ satisfies $k\le\max\{1,5w_m\}\le5b$, and scan widths never decrease
on constituent calls. Thus $\Scan_{m,J}^L(x,5b)$ inspects every pruned row and
every constituent, so it accepts if and only if $F_{m,J}^L(x)$ is complete. On
failure, $F_{m,J}^L(x)$ is incomplete and passes a width-$0$ scan, so
\eqref{eq:miss} gives $\mu(x)\ge2J-b+4>16B\ge16\log M$, whence $G(x)>M$.

Since $\lambda_L=(9/4)^{B+1}>2N$ and every path in $D$ has length less than
$N$, \eqref{eq:length} implies that any exit of a block at input grade $L$ has
output grade less than $L$ (more generally, an exit at input grade $g$ has
output grade at most $\max\{g,L\}$). By \eqref{eq:witness} and
Lemma~\ref{lem:mono}, every class-$d$ exit of $F_{m,J}^L(x)$ therefore ends in
$X_{m+d,J}^L=Y_{m+d}$. Finally, $D_{b,J}^L=N2^{\rho-2L}<1$ by
\eqref{eq:params}, so Lemma~\ref{lem:density} implies that $Y_m=\varnothing$
for all $m\ge b$; in particular, $m+d<b$.
\end{proof}

\section{Decoding in logarithmic space}\label{sec:access}

Corollary~\ref{cor:top} provides the system of blocks required for
Theorem~\ref{thm:access}. To access it in logarithmic space, we never store a
table or a block explicitly; instead we support two types of queries at a cell
$(m,j)$ and input grade $g$:
\begin{description}[leftmargin=0pt,labelwidth=0pt,labelsep=0pt,style=nextline]
\item[$\Tab(\delta)$] For an inspected offset $\delta$ at $(m,j,g)$, count a
row up to $2^k$, count a column up to $T_k$, or traverse a surviving entry in a
specified direction subject to a specified rule.
\item[$\Scan(p)$] Evaluate $\Scan_{m,j}^g(x,p)$ at the cursor vertex $x$. In
particular, $\Scan(0)$ tests membership $x\in X_{m,j}^g$ (an \emph{eligibility
test}). A counting version of the scan adds the reward
$\sum_{\pi\in\Int(F)}f(\End(\pi))$ to a shared accumulator $Z$ capped at $M$;
only the top-level scan $\Scan_{m,J}^L(x,5b)$ of Corollary~\ref{cor:top} and
its constituent scans run in counting mode.
\end{description}
All queries share the vertex cursor. Counting tests and scans restore the
cursor on return. A successful traversal replaces the cursor vertex and
address (or edge number) by the opposite vertex and address, as in
\eqref{eq:rot}, while failure leaves both unchanged. This convention matters
even for malformed addresses, since we enumerate candidate strings without
knowing which are valid.

For each class $d$ at a fixed cell $(m,j)$ and input grade $g$, view the
class-$d$ exits as a directed multigraph on $V$ with no outgoing exits at
ineligible vertices. We construct a rotation $\Rot_d$ for this multigraph with
$Cd$-bit numbers at each end, where $C=3072$ throughout this section. The
forward direction also returns the output grade. The reverse direction takes
the same \emph{input} grade $g$ and finds the corresponding tail without being
given the output grade.

\subsection{Table queries and local ranks}\label{sec:ranks}

At level zero, $\Rot_d$ uses the $\rho$-bit input edge numbers padded with
zeros to length $Cd$, where $d$ is given by \eqref{eq:base}. At a positive
level, order each row of an inspection table by the old outgoing numbers and
each column by the old incoming numbers, omitting overflowing rows from the
columns. Ranks start at zero. The row and column ranks of an exit need not
agree: if the first exit in a row is the third in its column, a forward move
replaces rank $0$ by rank $2$, which keeps parallel exits distinct in both
directions.

\begin{lemma}\label{lem:table}
Given rotations and scans for earlier cells, $\Tab(\delta)$ can be implemented
while retaining $O(k)$ bits across recursive calls, apart from the shared
registers and query parameters. The traversal for a fixed rule is a partial
bijection on vertex--number pairs.
\end{lemma}
\begin{proof}
The old rotation $\Rot_{\delta+1}$ at $(m-1,j,g)$ has number length
$a=C(\delta+1)\le2Ck$. Enumerate its $a$-bit strings in increasing order. In a
row, count successful forward moves; in a column, use inverse moves and count
an entry only if the row at the resulting tail survives (the row test itself
uses only old rotations). Undo each successful move before trying the next
string.

Just before an entry is counted, the counter equals its rank, so the same
enumeration converts numbers to ranks and ranks to numbers. The counter, trial
string, and return number take $O(a)$ bits, so the rank computation never uses
the accumulator as catalytic space \cite{Catalytic}. In a size test we stop as
soon as the threshold is reached; for ranks in a surviving row or light column
the relevant threshold is never reached.

For a light entry, store the rank in $32(k+2)$ bits at each end and append the
grade offset
\begin{equation}\label{eq:offset}
 h-g+2\in\{0,\ldots,k+1\}
\end{equation}
in $k+1$ bits. We call this $(32(k+2)+k+1)$-bit encoding a \emph{light field}
of width $k$. To traverse a light entry, convert the supplied rank to its old
number, move, and convert the opposite number to the opposite rank. Check the
row and column thresholds and verify the offset using the old forward rotation
(in reverse, after reaching the tail, repeat the forward move and undo it to
perform this check). At $\delta=0$ the position distinguishes Follow from Stop;
at $\delta>0$, evaluating \eqref{eq:insert} at the head distinguishes Retain
from Substitute.

For a renewal, use the old numbers directly at both ends and verify row
survival together with the two renewal conditions. Because the grade difference
$h-g$ need not be small here, test the condition $h\ge g+k$ as soon as the old
output grade is returned and retain only the Boolean result; when the output
grade is needed, obtain it again by performing the forward move last, avoiding
saving a large grade value across another call. For every rule, keep the
original number and the inverse until all checks pass, and undo the move on any
mismatch. These operations preserve the identity of each occurrence in both
directions.
\end{proof}

\subsection{Exit rotations and scan evaluation}\label{sec:code}

We now compose local moves across the stages of a trace by acting on separate
fields of a string, as in the rotation for a graph power \cite{RVW,RTV,Rei},
except that the graphs and field widths vary along the walk and both directions
must agree on the sequence of moves before starting (Figure~\ref{fig:exit-code}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
  \draw[fill=linkblue!10,draw=linkblue!70,thick] (0,0) rectangle (2.6,0.95);
  \node[align=center] at (1.3,0.48) {Inherit stage\\{\scriptsize $f$, tag, (follow)}};

  \draw[fill=linkgreen!12,draw=linkgreen!75,thick] (2.6,0) rectangle (7.9,0.95);
  \node[align=center] at (5.25,0.48) {Substitute stage (width $k$)\\{\scriptsize $f$, tag, (follow), $1^{k-1}0$, light field}};

  \draw[fill=black!4,draw=black!45,thick] (7.9,0) rectangle (8.7,0.95);
  \node at (8.3,0.48) {$\cdots$};

  \draw[fill=vermilion!10,draw=vermilion!75,thick] (8.7,0) rectangle (13.4,0.95);
  \node[align=center] at (11.05,0.48) {Final stage (class $e$)\\{\scriptsize Renew / Stop / Retain / Base}};

  \draw[fill=black!6,draw=black!40,thick] (13.4,0) rectangle (15.2,0.95);
  \node[align=center] at (14.3,0.48) {Zero pad\\{\scriptsize $0\cdots0$}};

  \node[above=2pt,text=linkblue] at (1.3,0.95) {$\le C/4$};
  \node[above=2pt,text=linkgreen] at (5.25,0.95) {$\le Ck/4$};
  \node[above=2pt,text=vermilion] at (11.05,0.95) {$\le Ce/4 + Ce/5$};

  \draw[decorate,decoration={brace,amplitude=5pt,mirror},thick,linkblue]
    (0.05,-0.15) -- (13.35,-0.15)
    node[midway,below=6pt,text=linkblue]
    {trace payload $\le \frac{C}{4}(H_0+W+e)+\frac{C}{5}e \le \frac{9}{10}Cd$ bits (Lemma~\ref{lem:trace})};

  \draw[decorate,decoration={brace,amplitude=5pt,mirror},thick]
    (0.05,-0.95) -- (15.15,-0.95)
    node[midway,below=6pt]
    {fixed total length $Cd$ bits (reverse direction modifies only local number fields; tags, offsets, and widths stay fixed)};
\end{tikzpicture}
\caption{Layout of a $Cd$-bit exit address in Lemma~\ref{lem:rotation}. Each
stage along the trace contributes one record, followed by a single block of
zero padding.}
\label{fig:exit-code}
\end{figure}

\begin{lemma}\label{lem:rotation}
Given table queries and eligibility tests through cell $(m,j)$, a rotation
$\Rot_d$ at $(m,j)$ can be executed using $O(d)$ local bits apart from the
cursor and current parameters. Each class-$d$ exit has exactly one valid
outgoing number and exactly one valid incoming number.
\end{lemma}
\begin{proof}
Encode an exit using one record per stage of the trace in
Lemma~\ref{lem:trace}. At a positive level, use $1$ bit to indicate whether a
follow step occurs and $3$ bits to specify the rule at that stage. If a follow
step occurs, include a light field of width $1$; its offset determines the
grade $g$ at the second position. In the following list, $d$ denotes the
current class:
\begin{description}[leftmargin=1.2em,labelindent=0pt]
\item[Inherit.] Require $d>5w_m$ and continue at $(m-1,j,g)$ with class $d+1$,
using no further local number.
\item[Renew.] Require $d=10k$ and store an old number of length $C(\delta+1)$,
together with $1$ bit distinguishing $\delta=0$ from $\delta=1$ when $k=1$
(otherwise $\delta=k$).
\item[Stop.] Require the second position and $d=10$, store a light field for
$\delta=0$, and return output grade $h+1$.
\item[Retain.] Store a light field for $\delta=k=d$ and return output grade $h$.
\item[Substitute.] Store $1^{k-1}0$ with $1\le k<d$ and a light field for
$\delta=k$, then continue at $(m,j-2k,h)$ with class $d-k$.
\end{description}
At level zero, require \eqref{eq:base} and store one $\rho$-bit input edge
number. A record whose trace continues returns the output grade of its final
record. The follow and substitution offsets determine every subsequent input
grade from the starting grade and the string alone.

A light field of width $k$ has length $32(k+2)+k+1\le98k$. Counting the tag,
optional follow step, and local fields, each inheritance uses at most $C/4$
bits, each substitution of width $k$ uses at most $Ck/4$ bits, and the final
record uses at most $Ce/4$ bits excluding any old number in a renewal (this
includes the base case since $\rho\le e$). A final renewal adds at most
$2Ck=Ce/5$ bits. By \eqref{eq:trace}, the entire trace therefore fits in
\[
 \frac C4(H_0+W+e)+\frac C5e\le\frac9{10}Cd
\]
bits, where $d$ is now the initial class. Pad once with trailing zeros to
length $Cd$.

To execute $\Rot_d$, first parse the string, rejecting invalid tags, inspection
ranges, classes, bands, offsets, negative grades, or padding, and enforce the
trace bound \eqref{eq:trace} during parsing so that local work stays $O(d)$
even on invalid inputs. Then verify eligibility at each block root along the
trace and apply the indicated moves to their fields. The inverse code modifies
only the local numbers while keeping tags, offsets, and widths fixed; in
reverse, apply the inverse operations in reverse order and check eligibility
upon reaching each block root. If any check fails, undo the completed portion
of the walk. To locate any stage, store its ordinal and re-parse the string
from the beginning; all ordinals and the entire code fit in $O(d)$ bits.

Equation~\eqref{eq:old} guarantees eligibility after a follow step, and
\eqref{eq:insert} guarantees it at a substitution. Each valid move is uniquely
determined by its rule and local number; conversely, every exit determines the
unique occurrence expanded at each stage and hence the follow bit, rule, width,
and rank or old number there. Induction on the trace therefore establishes both
uniqueness assertions.
\end{proof}

\begin{lemma}\label{lem:scan}
A scan can be evaluated using table queries at its cell, earlier scans, and
eligibility tests. On success, a counting scan started at $(m,J,L)$ with width
$5b$ adds the reward of $F_{m,J}^L(x)$ to $Z$ up to the cap $M$.
\end{lemma}
\begin{proof}
Implement $\Scan(0)$ directly from \eqref{eq:gate} by testing earlier
eligibility bits and enumerating the marks in \eqref{eq:mark}--\eqref{eq:delay}
using column counts and earlier eligibility tests (levels $m\le\rho$ use the
base condition $X_{m,j}^g=V$).

For $p>0$, first test eligibility. At each visited position, scan the preceding
block $F_{m-1,j}^g(v)$ at width $p$, then inspect all rows of width $k\le p$.
Reject if any such row overflows. For $\delta>0$, try every surviving row rank
with every allowed offset under the Substitute rule; on success, scan the
inserted block at width $p+k$ and move back. For $\delta=0$ at the first
position, try rank $0$ with all allowed offsets under the Follow rule; if one
succeeds (at most one can, as the surviving row has size at most $1$), visit
the second position, retaining the inverse field to return even on failure.
For each entry of the specified rule, a unique offset succeeds.

A single bit records counting mode and is inherited only by constituent calls;
eligibility and insertion tests always run with this bit off. Notice that
$2p+j$ is invariant under constituent calls, since $(p,j)$ becomes $(p+q,j-2q)$:
it equals $10b+J$ throughout a counting scan, whereas any insertion test at
nonnegative band satisfies $2p'+j'=j+2k\le2J$. Every width in a counting scan
is at least $5b$, so no constituent is skipped. At level zero, add $f(x)$ to
$Z$ (capped at $M$) if and only if the counting bit is on. Because the internal
occurrences of a block are the disjoint union of the prefixed internal
occurrences of its constituents, induction yields the exact capped reward. If
the top-level scan fails, discard $Z$.
\end{proof}

\subsection{Space accounting across nested calls}\label{sec:space}

We now bound the space retained across nested calls. The active procedure may
use $O(B)$ temporary bits, while only a small state may remain saved during a
recursive call. As in small-space graph transformations \cite{Gol,Rei,OAI}, the
cursor and the input/output registers are shared across all levels of
recursion.

Inline the rotation procedure of Lemma~\ref{lem:rotation} wherever it is
called, leaving only table queries and scans as recursive calls. At cell
$(m,j)$ and input grade $g$, assign a query $q$ the width parameter $\beta(q)$
and potential $\Phi(q)$ defined by
\begin{equation}\label{eq:potential}
 \beta(\Tab(\delta))=\max\{1,\delta\},\qquad
 \beta(\Scan(p))=2p,\qquad
 \Phi(q)=10(m+j)+\beta(q)+g.
\end{equation}
Table queries invoke only earlier cells, eligibility tests invoke only earlier
cells by \eqref{eq:delay}, and a positive-width scan invokes either earlier
cells or a narrower table query at its own cell (Table~\ref{tab:calls}). At the
outermost level we use scans of width $5b$ and rotations with $m+d\le b$;
inside a table query, reading $\Rot_{\delta+1}$ starts with
$(m-1)+(\delta+1)\le6b$, and along any trace the sum of level and current class
never increases. Thus invalid indices are rejected before any recursive call.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Recursive call $q \to q'$ & Cell drop $D_0$ & $\beta'-\beta$ & $g'-g$ & Local bits saved \\
\midrule
$\Tab(\delta)\to\Tab(\delta')$ (via trace) & $\ge u$ ($u=m-m'\ge1$) & $\le 6u-k$ & $\le 2D_0$ & $O(k)$ \\
$\Tab(\delta)\to\Scan(0)$ (eligibility) & $\ge 1$ & $-k$ & $\le 2D_0$ & $O(k)$ \\
$\Tab(\delta)\to\Scan(2k)$ (insertion \eqref{eq:insert}) & $2k$ & $+3k$ & $\le k-1$ & $O(k)$ \\
$\Scan(0)\to$ mark query / earlier $\Scan(0)$ & $m-a\ge k$ & $\le k$ & $\le 2$ & $O(1)$ + param.\ diffs \\
$\Scan(p)\to\Tab(\delta)$ ($k\le p$) & $0$ & $k-2p\le -k$ & $\le 0$ & $O(k)$ \\
$\Scan(p)\to\Scan(p)$ (preceding block) & $1$ & $0$ & $\le 0$ & $O(1)$ \\
$\Scan(p)\to\Scan(p+k)$ (substituted block) & $2k$ & $+2k$ & $\le k-1$ & $O(k)$ \\
\bottomrule
\end{tabular*}
\caption{Parameter changes and saved local state for all recursive calls in
Lemma~\ref{lem:space}, where $D_0=(m-m')+(j-j')$. Every row satisfies
\eqref{eq:step}, ensuring $\Phi(q')<\Phi(q)$ and paying for all retained bits.}
\label{tab:calls}
\end{table}

\begin{lemma}[Space per call]\label{lem:space}
For every recursive call from $q$ to $q'$, we have $\Phi(q')<\Phi(q)$. Apart
from shared registers, the caller need retain only $O(\Phi(q)-\Phi(q'))$ bits
until the call returns.
\end{lemma}
\begin{proof}
Write $\beta=\beta(q)$, $\beta'=\beta(q')$, and $D_0=(m-m')+(j-j')$; neither
$m$ nor $j$ increases. We first verify that, before charging for changes in the
shared indices,
\begin{equation}\label{eq:step}
 \beta'\le\beta+6D_0,\qquad
 g'\le g+2D_0,\qquad
 \text{local bits saved}\ =O\bigl(1+D_0+\pos{\beta-\beta'}\bigr),
\end{equation}
where $a_+=\max\{a,0\}$.

\emph{Calls from a table query.} The old rotation at level $m-1$ starts with
class $\delta+1\le5w_m+1$. If its trace invokes a table query at level $m'>0$,
put $u=m-m'\ge1$. Only inheritance increases the class, by at most $1$ per level
drop, so
\begin{equation}\label{eq:dyadic}
 \beta'\le\min\{5w_{m'},5w_m+u\}\le6u.
\end{equation}
Indeed, if $w_m\le u$ the second term is at most $6u$; otherwise $w_m>u$, so
$w_{m'}=2^{\nu_2(m-u)}=2^{\nu_2(u)}\le u$ and the first term is at most $5u$.
An eligibility test has $\beta'=0$, and a direct insertion test \eqref{eq:insert}
has $\beta'=4k$ with $D_0=2k$. All local state (the old code, position, rank
conversions, and loop counters) takes $O(k)$ bits since $\delta+1\le2k$, which
fits \eqref{eq:step} because $k=\beta\le\pos{\beta-\beta'}+6D_0$. Along the
trace, a follow step does not raise the grade, while a substitution of width
$k'$ raises it by at most $k'-1$ and lowers the band by $2k'$; any grade
increase at Stop or Renew affects only the returned value.

\emph{Calls from a scan.} For $\Scan(0)$, the only nontrivial loops enumerate
marks. A mark from level $a$ satisfies $k\le m-a$ and queries a grade at most
$g+2$. The queried level, width, and grade are recoverable from the call
parameters, together with $1$ bit to distinguish $\delta=0$ from $\delta=1$ at
width $1$ (for the first term of \eqref{eq:mark}, the grade drop determines
$k$). Thus the loop retains only its case tag and return instruction beyond the
parameter changes. For a positive-width scan, any table call at its cell has
$k\le p=\beta/2$, so $\beta-\beta'\ge k$ pays for the $O(k)$ enumeration
fields. Before scanning the preceding block, release all temporary row
enumeration storage so that only a constant-size inverse for a possible follow
step remains. For a substituted block, both $\beta'-\beta$ and $D_0$ equal
$2k$, paying for its rank, offset, and inverse. Grade changes satisfy the same
bounds as above, confirming \eqref{eq:step} in all cases.

\emph{Parameters and return records.} Set $\Delta=10D_0+\beta-\beta'$. By
\eqref{eq:step},
\begin{equation}\label{eq:pay}
 \Delta\ge4D_0+\pos{\beta-\beta'},\qquad
 \Phi(q)-\Phi(q')\ge\tfrac12\Delta+\pos{g-g'}.
\end{equation}
When $D_0=0$, the caller is a positive-width scan calling a table with
$\beta'<\beta$, so $\Phi(q)-\Phi(q')$ is always strictly positive. Store
$(m,j,\beta,g)$ in shared registers and require every callee to return with its
own parameters intact. Record the signed differences in unary in the caller's
stack frame and reverse them upon return; \eqref{eq:step} and \eqref{eq:pay}
pay for all these differences, including the grade change. The query type, the
width-one bit, the counting bit, and a finite return label capture the
remaining control state. Resetting work heads to the boundaries of the shared
fields at each call avoids storing absolute tape positions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:access}]
Start at grade $L$ and band $J$. The top-level scan $\Scan_{m,J}^L(x,5b)$ has
potential $O(B)$. For an outer rotation $\Rot_d$ with $m+d\le b$, its code
uses $O(B)$ bits and every query invoked directly by its procedure has
potential $O(B)$ by Lemma~\ref{lem:trace} and the bounds on grade increases.
Every call chain $q_0,q_1,\ldots,q_r$ therefore satisfies
\[
 \sum_{i=0}^{r-1}\bigl(\Phi(q_i)-\Phi(q_{i+1})\bigr)
   =\Phi(q_0)-\Phi(q_r)=O(B),
\]
so Lemma~\ref{lem:space} bounds the entire recursion stack by $O(B)$ bits. Each
input grade is $O(B)$, and so is each output grade by the proof of
Corollary~\ref{cor:top}. The active work area, the cursor, and the accumulator
$Z$ are charged once. All loops are finite and recursion strictly decreases the
nonnegative integer potential $\Phi$. Using Lemma~\ref{lem:scan} for rewards
and Lemma~\ref{lem:rotation} for exits (resetting the next input grade to $L$
via Corollary~\ref{cor:top}) proves Theorem~\ref{thm:access} and completes the
proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Reachability and validation}\label{sec:classes}

\begin{proof}[Proof of Corollary~\ref{cor:classes}]
For a directed graph $D$ with $N$ vertices, form its time expansion
on $V\times\{0,\ldots,N\}$. Each edge $x\to y$ induces an edge
$(x,i)\to(y,i+1)$ for each $i<N$. A path from $(s,0)$ to $(v,i)$
is exactly a walk of length $i$ from $s$ to $v$, including its edge
choices. Some vertex in layer $N$ is reachable precisely when a cycle
is reachable from $s$. Such a cycle gives infinitely many walks.
Otherwise the expansion counts all walks from $s$. Bounding simple
paths in a cyclic graph is a different restriction \cite{DS}.

To decide $\ST$, consider each source $x$ in turn. Test the volume
at $(x,0)$ with cap $Np+1$. If it reaches the cap, some original
endpoint has more than $p$ walks from $x$. Otherwise use the exact
part of Theorem~\ref{thm:main} to check the last layer and, for each
$v$, sum the counts at $(v,i)$ over the layers. Reject if layer $N$
is reached or any sum exceeds $p$. Finally check reachability of the
designated pair. The unary encoding of $p$ and the polynomial size
of the expansion give logarithmic space.

For a machine witnessing membership in $\RF$, the configuration graph
has polynomial size and its transitions can be enumerated in logspace.
Keep distinct transitions as parallel edges. A reachable cycle would
violate polynomial reach ambiguity. The total volume at the initial
configuration is at most the number of configurations times the
polynomial ambiguity bound. In the time expansion, test each accepting
configuration and each time in turn using Theorem~\ref{thm:main}.
This proves $\RF\subseteq\Lclass$. The inclusions
$\Lclass\subseteq\RU\subseteq\RF$ and $\StUL\subseteq\RU$ follow
from the definitions.
\end{proof}

\section{Counting with imperfect reachability predictions}\label{sec:color}

A single $s$--$t$ path can coexist with an exponential number of paths leaving
$s$ and an exponential number entering $t$. We now give a deterministic
algorithm for this setting that uses a vertex two-coloring to divide the work
between a forward count and a collection of backward counts. Its output is
always an upper bound on the capped $s$--$t$ count, allowing us to try a family
of colorings without knowing which one is accurate.

\subsection{Prediction errors and one-sided counting}\label{sec:color-main}

Fix distinct vertices $s,t$ of the DAG $D$. Partition $V$ into a red set $R$
and a blue set $V_B$ with $s,t\in V_B$. Intuitively, a red vertex is predicted
to be reachable from $s$, while a blue vertex other than $s$ is predicted to
reach $t$. Let
\[
 S=\{x:s\reach x\},\qquad T=\{x:x\reach t\}.
\]
The \emph{blue projection} $H_0$ is the simple graph on $V_B$ having an edge
$u\to v$ whenever some nonempty path from $u$ to $v$ in $D$ has only red
internal vertices. Splitting any path at its successive blue vertices is
unique; weighting each projected edge by the number of realizations of its
red-internal segment preserves path counts, as in weighted elimination of
empty transitions \cite{Moh}.

For a directed graph $K$, let $\tau(K)$ count the distinct vertex sequences of
directed paths in $K$, including singletons and the empty sequence (thus $\tau$
ignores parallel edges). Write $K[W]$ for the subgraph induced by $W$.

\begin{definition}[Prediction errors]\label{def:error}
A set $A\subseteq V$ is \emph{forward-closed} if every edge leaving a vertex of
$A$ ends in $A$. Consider any forward-closed $A$ satisfying
\begin{equation}\label{eq:closed}
 S\subseteq A,\qquad A\cap T=S\cap T .
\end{equation}
Let $R^-=R\setminus A$ and $B^-=(V_B\cap A)\setminus(T\cup\{s\})$. The coloring
$(R,V_B)$ has \emph{error bound} $Q$ relative to $A$ if
\begin{equation}\label{eq:errors}
 \max\bigl\{\tau(D[R^-]),\ \tau(H_0[B^-])\bigr\}\le Q .
\end{equation}
\end{definition}

Taking $A=S$ charges every false red prediction and every false blue prediction
reachable from $s$; enlarging $A$ can eliminate many red errors
(Figure~\ref{fig:color-decomp}). The algorithm does not need to know $A$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\footnotesize]
  \draw[draw=linkblue!70,fill=linkblue!5,rounded corners=6pt]
    (0,0) rectangle (8.4,4.45);
  \node[anchor=north west,text=linkblue,font=\small\bfseries] at (0.2,4.33)
    {Forward-closed $A\supseteq S$};
  \node[anchor=south west,text=linkblue!85] at (0.2,0.08)
    {(no edges of $D$ leave $A$)};

  \draw[draw=black!45,fill=black!3,rounded corners=6pt]
    (9.0,0) rectangle (14.4,4.45);
  \node[anchor=north west,font=\small\bfseries] at (9.2,4.33) {$V\setminus A$};

  \draw[draw=linkgreen!75,fill=linkgreen!9,rounded corners=4pt]
    (0.35,2.15) rectangle (14.05,3.72);
  \node[anchor=north east,text=linkgreen,font=\small] at (13.9,3.64) {$T=\{x:x\reach t\}$};
  \node[anchor=north west,text=linkgreen] at (0.5,3.64) {$A\cap T = S\cap T$};

  \fill[linkblue] (1.15,2.65) circle(2.6pt) node[below=2pt] {$s$};
  \fill[vermilion] (2.8,2.72) circle(2.2pt);
  \fill[vermilion] (4.0,2.45) circle(2.2pt);
  \fill[linkblue] (5.4,2.65) circle(2.6pt) node[below=2pt] {$u$};
  \fill[linkblue] (7.6,2.65) circle(2.6pt) node[below=2pt] {$t$};

  \draw[->,vermilion!80] (1.24,2.66) -- (2.71,2.71);
  \draw[->,vermilion!80] (2.89,2.70) -- (3.91,2.47);
  \draw[->,vermilion!80] (4.09,2.47) -- (5.31,2.63);
  \draw[->,linkblue,dashed] (1.22,2.74) to[bend left=20]
    node[pos=0.64,above=1pt,font=\scriptsize,text=linkblue] {real edge in $H$} (5.33,2.74);
  \draw[->,linkblue] (5.49,2.65) -- (7.51,2.65);

  \draw[dashed,draw=vermilion!80,fill=vermilion!7,rounded corners=4pt]
    (3.75,0.58) rectangle (8.05,1.82);
  \node[anchor=north west,text=vermilion] at (3.88,1.76)
    {$B^-=(V_B\cap A)\setminus(T\cup\{s\})$};
  \fill[linkblue] (4.95,1.02) circle(2.4pt) node[below=1pt,font=\scriptsize] {$v$};
  \fill[linkblue] (6.95,1.02) circle(2.4pt);
  \draw[->,linkblue!80] (5.04,1.02) -- (6.86,1.02);

  \draw[->,vermilion,very thick,dotted] (1.20,2.56) to[bend right=18] (4.86,1.04);
  \node[font=\scriptsize,text=vermilion,align=left,anchor=west] at (0.25,1.02)
    {artificial edge $s\to v$\\(if $G_{J_v}(v)>C_0$)};

  \draw[dashed,draw=vermilion!80,fill=vermilion!7,rounded corners=4pt]
    (9.35,0.58) rectangle (14.05,1.82);
  \node[anchor=north west,text=vermilion] at (9.48,1.76) {$R^-=R\setminus A$};
  \fill[vermilion] (10.35,1.02) circle(2.2pt);
  \fill[vermilion] (11.75,1.06) circle(2.2pt);
  \fill[vermilion] (13.15,0.98) circle(2.2pt);
  \draw[->,vermilion!80] (10.44,1.02) -- (11.66,1.06);
  \draw[->,vermilion!80] (11.84,1.05) -- (13.06,0.99);
\end{tikzpicture}
\caption{Decomposition of $D$ relative to a coloring $(R,V_B)$ and a
forward-closed set $A$ satisfying \eqref{eq:closed}. Red and blue vertices are
shown in vermilion and blue. Bounding $\tau(D[R^-])$ ensures that columns
outside $A\setminus T$ are never replaced, so artificial edges enter only
$A\setminus T$ and cannot reach $t$; bounding $\tau(H_0[B^-])$ keeps the
forward volume $G_H(s)$ within $C_0$.}
\label{fig:color-decomp}
\end{figure}

\begin{theorem}[One-sided counting]\label{thm:color}
Given $M,Q\ge1$ and a coloring $(R,V_B)$ whose vertex colors can be queried in
space $a$, a deterministic algorithm uses $O(a+\log(N+E+M+Q))$ space to return
an integer $Z$ satisfying
\[
 \min\{M,P_D(s,t)\}\le Z\le M .
\]
Equality holds on the left whenever some forward-closed set $A$ satisfies
\eqref{eq:closed} and \eqref{eq:errors}. For a uniformly accessible family of
colorings indexed by $d$ bits, taking the minimum over the family costs $O(d)$
additional bits of space, and it suffices that at least one coloring satisfy
\eqref{eq:closed}--\eqref{eq:errors} when $P_D(s,t)<M$.
\end{theorem}

If at most $r$ vertices of each color are erroneous for $A=S$, one may take
$Q=2^r$, since a topological ordering fixes the order of any subset of vertices
along a path; the error allowance then costs only $O(r)$ extra bits. For $M=1$,
a good coloring is needed only when $s$ cannot reach $t$, in which case any
forward-closed set $A$ containing $s$ and excluding $t$ satisfies
\eqref{eq:closed}.

To prove Theorem~\ref{thm:color}, we first extend Theorem~\ref{thm:main} to
edge-weighted simple DAGs with bounded unweighted volume.

\begin{lemma}[Weighted paths]\label{lem:weight}
Let $K$ be a simple $N$-vertex DAG with nonnegative integer edge weights
available up to cap $M$. For $C_0\ge1$, we can test whether the unweighted
volume $G_K(x)$ exceeds $C_0$ and, if $G_K(x)\le C_0$, compute
\[
 \min\left\{M,\ \sum_{\pi:x\reach y}\prod_{e\in\pi}w(e)\right\}
\]
in $O(\log(N+C_0+M))$ space plus the space for one edge query.
\end{lemma}
\begin{proof}
Test $G_K(x)$ at cap $C_0+1$ via Theorem~\ref{thm:main}. If $G_K(x)\le C_0$,
enumerate all paths from $x$ by rank as in combinatorial unranking \cite{Wil}.
For each rank from $0$ to $G_K(x)-1$, start at $x$ with running product $1$. At
rank $0$, stop and add the product to the sum if the current vertex is $y$.
Otherwise subtract $1$ for stopping, and scan the out-neighbors in order:
subtract each neighbor's volume while it does not exceed the remaining rank,
and at the first strictly larger volume descend to that neighbor and multiply
by its edge weight. Equation~\eqref{eq:volume} ensures a unique choice.

Every queried neighbor is reachable from $x$, so its volume is at most $C_0$
and Theorem~\ref{thm:main} computes it exactly. Only the current vertex, loop
indices, ranks, product, and sum need to be stored; capping all sums and
products at $M$ preserves the capped answer since all weights are nonnegative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:color}]
Write $P=P_D(s,t)$ and set $C_0=(N+1)(1+NM)Q$. Treat parallel-edge
multiplicities as edge weights; all volume tests below refer to the underlying
simple graphs.

We first define an auxiliary weighted DAG $H$ on the blue vertices $V_B$,
computed one column at a time, with no edges entering $s$. For each blue vertex
$v\ne s$, reverse all edges of $D$ and remove all outgoing edges of every blue
vertex other than $v$, forming a graph $J_v$ (so no path from $v$ in $J_v$
continues past the first other blue vertex it visits). Define column $v$ of $H$
as follows:
\begin{enumerate}
\item If $G_{J_v}(v)\le C_0$, then for each blue $u\ne v$ give the edge
$u\to v$ the capped weighted count (at cap $M$) of paths from $v$ to $u$ in
$J_v$, omitting zero-weight edges. Call these \emph{real edges}.
\item If $G_{J_v}(v)>C_0$, replace the entire column by a single
\emph{artificial edge} $s\to v$ of weight $M$.
\end{enumerate}
Real edges respect the topological order of $D$ and artificial edges all leave
the source $s$, so $H$ is acyclic. Next, run Lemma~\ref{lem:weight} on $H$ from
$s$: if $G_H(s)>C_0$, return $M$; otherwise return the capped weighted count
from $s$ to $t$ in $H$. Each edge query to $H$ evaluates one reverse graph
$J_v$, so the two nested calls to Lemma~\ref{lem:weight} have constant depth,
and $\log C_0=O(\log(N+M+Q))$, giving the claimed space bound.

We first verify that $\min\{M,P\}\le Z\le M$ holds for every coloring. Real
edges count precisely the paths in $D$ that avoid replaced columns, up to cap
$M$, since every path splits uniquely at its blue vertices and multiplying edge
weights counts independent realizations of the intervening segments. If some
$s$--$t$ path in $D$ visits a replaced vertex, let $v$ be the last replaced
vertex along it. Its suffix projects to real edges in $H$ and cannot revisit
$s$, so prepending the artificial edge $s\to v$ yields an $s$--$t$ path in $H$
of weight at least $M$ (even if $v=t$). Hence neither column replacement nor
the forward volume cap can cause an underestimate.

Now assume $P<M$ and fix a forward-closed set $A$ satisfying \eqref{eq:closed}
and \eqref{eq:errors}. We claim that column $v$ can be replaced only when
$v\in A\setminus T$. Consider any path from $v$ in $J_v$, omitting its optional
final blue step.
\begin{itemize}
\item If $v\notin A$, then every subsequent vertex belongs to $R^-=R\setminus A$,
because a reversed path cannot enter the forward-closed set $A$ from outside.
\item If $v\in A\cap T$, then any initial red vertices inside $A$ belong to
$S\cap T$ by \eqref{eq:closed}. For each possible last such vertex $x$,
reversing that initial segment and attaching a fixed $s$--$x$ prefix and a
fixed $v$--$t$ suffix (fixing one realization per simple edge) yields an
$s$--$t$ path in $D$ that uniquely determines the initial segment, so there are
at most $P$ choices per $x$, plus $1$ for the empty initial segment. Once the
reversed path leaves $A$, all remaining red vertices lie in $R^-$.
\end{itemize}
In either case, there are at most $1+NP$ choices for the initial part, at most
$Q$ choices for the sequence in $R^-$, and at most $N+1$ choices for the
optional final blue step, so
\[
 G_{J_v}(v)\le(N+1)(1+NP)Q\le C_0.
\]
Thus every replaced vertex lies in $A\setminus T$. Consequently, no original
$s$--$t$ path is lost, and no artificial edge $s\to v$ can contribute to the
target count (since $v\notin T$ cannot reach $t$ via real edges).

Finally, we bound $G_H(s)$ to show that the forward count is exact. Every path
from $s$ in $H$ stays inside $A$ (because $s\in A$, $A$ is forward-closed, and
artificial edges only enter $A\setminus T$). Split any path from $s$ in $H$
immediately after its last vertex in $T$, or immediately after $s$ if it meets
no vertex of $T$. The prefix uses only real edges; expanding each edge by a
fixed realization and appending a fixed suffix to $t$ shows that each endpoint
in $T$ admits at most $P$ such prefixes. The remaining vertices form a path in
$H_0[B^-]$ (only the first edge leaving $s$ can be artificial, and it is not
internal to the suffix). Hence
\[
 G_H(s)\le(1+NP)Q\le C_0,
\]
so the forward count returns $P$ exactly. When $P\ge M$, validity alone forces
$Z=M$. For a $d$-bit family of colorings, enumerate the indices and keep the
minimum answer while reusing the workspace.
\end{proof}

\subsection{Colorings from short witnesses}\label{sec:short}

We next obtain a coloring on a subgraph induced by paths admitting a short
decomposition into low-volume segments. Write $\Gamma$ for the input DAG. Let
$G_d^+(x)$ and $G_d^-(y)$ count paths of length at most $d$ starting at $x$ and
ending at $y$, respectively, including empty paths. Fix $K\ge1$. Call a path
from $x$ to $y$ a \emph{segment} if it is a single input edge or has length
$d\ge1$ satisfying
\[
 \min\{G_d^+(x),G_d^-(y)\}\le K .
\]
Form a simple shortcut graph $S^\ast$ with one edge $x\to y$ for each ordered
pair joined by a segment. For $1\le h\le N$, set
\begin{equation}\label{eq:short}
 S_h=\{v:\dist_{S^\ast}(s,v)\le h\},\quad
 T_h=\{v:\dist_{S^\ast}(v,t)\le h\},\quad W_h=S_h\cup T_h.
\end{equation}

\begin{corollary}[Short witnesses on either side]\label{cor:short}
Without any promise, the value $\min\{M,P_{\Gamma[W_h]}(s,t)\}$ is computable
deterministically in space
\[
 O\bigl(\log(N+E+K+M)+\log(N+2)\log(h+1)\bigr).
\]
It equals $\min\{M,P_\Gamma(s,t)\}$ whenever $W_h$ contains all vertices of at
least $\min\{M,P_\Gamma(s,t)\}$ distinct $s$--$t$ paths.
\end{corollary}
\begin{proof}
Every nonempty subpath of a segment is itself a segment: if $u,v$ are the
endpoints of a length-$\ell$ subpath of a length-$d$ segment from $x$ to $y$,
then prepending the $x$--$u$ prefix injects paths from $u$ of length at most
$\ell$ into those counted by $G_d^+(x)$, and appending the $v$--$y$ suffix
gives the reverse bound, so
\[
 G_\ell^+(u)\le G_d^+(x),\qquad G_\ell^-(v)\le G_d^-(y).
\]
(For a single-edge segment the claim is trivial.) Thus every witnessing path
for $S_h$ stays inside $S_h$, and likewise for $T_h$. In $\Gamma[W_h]$, color
$\{s\}\cup T_h$ blue and the remaining vertices red; both reachability
predictions hold with zero errors. Applying Theorem~\ref{thm:color} with $Q=1$
and $A$ equal to the reachable set in $\Gamma[W_h]$ yields the exact capped
count (the case $s=t$ is immediate).

To test an edge of $S^\ast$, first check for an input edge, then for each
$1\le d<N$ test $G_d^+(x)$ and $G_d^-(y)$ at cap $K+1$ by time expansion
through layer $d$; on a side passing the bound, an exact endpoint count at
layer $d$ decides whether a length-$d$ path exists. Evaluating the distance
predicates in \eqref{eq:short} via Savitch's midpoint recursion \cite{Sav}
uses $O(\log(N+2))$ bits at each of $O(\log(h+1))$ recursion levels plus one
active shortcut test. Because the final count runs on the original edges of
$\Gamma[W_h]$, distinct segmentations never overcount any path.
\end{proof}

A bound $p$ on paths from $s$ to every vertex, or from every vertex to $t$,
suffices with $K=Np$ and $h=1$. For polynomial $E,K,M$ and constant $h$, the
space is logarithmic.

\subsection{Examples}\label{sec:examples}

We conclude with three examples illustrating Theorem~\ref{thm:color} and
Corollary~\ref{cor:short}.

\begin{example}[Large endpoint volumes]\label{ex:large-vol}
Take a chain from $s$ through $v$ to $t$ with $n$ edges on each side of $v$.
Add a disjoint $n$-step chain with two parallel edges per step and an edge from
its end to $v$, and add another such chain reached by one edge from $v$ and
ending at a dead sink. All in- and out-degrees are at most $2$. At least $2^n$
paths start at $s$, at least $2^n$ end at $t$, and both volumes at $v$ are at
least $2^n$. Yet $G_n^+(s)=G_n^-(t)=n+1$, so Corollary~\ref{cor:short} with
$K=n+1$ and $h=1$ covers the unique $s$--$t$ path.
\end{example}

\begin{example}[A coloring beyond short witnesses]\label{ex:chains}
For $n\ge2$, take three chains $A_0,\ldots,A_n$, $C_0,\ldots,C_n$, and
$B_0,\ldots,B_n$, with $s=C_0$ and $t=C_n$. At even $i<n$, add edges
$A_i\to C_{i+1}$ and $C_i\to B_{i+1}$; at odd $i<n$, duplicate each outer chain
edge. Only the middle chain connects $s$ to $t$.

For any middle subpath of length $d\ge2$, both endpoint volumes in the segment
test are at least $2^{\floor{(d-2)/2}}$, since in either direction one can
leave the middle chain within two steps and then follow doubled edges at
alternating steps. Thus for polynomial $K$, reaching a middle vertex near the
midpoint from $s$, or reaching $t$ from it, requires $\Omega(N/\log N)$
segments. Coloring $s,t$ and every $A_i$ blue and all other vertices red
(Figure~\ref{fig:chains} for $n=4$), and taking $A$ to be the middle and bottom
chains, gives a forward-closed set with $A\cap T=S\cap T$ and both error sets
$R^-,B^-$ empty, so Theorem~\ref{thm:color} applies with $Q=1$.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.25cm,y=1.15cm,>=stealth,thick,font=\small]
\foreach \i in {0,1,2,3,4}{
 \node[text=linkblue] (A\i) at (\i,2) {$A_{\i}$};
 \node[text=vermilion] (B\i) at (\i,0) {$B_{\i}$};
}
\foreach \i in {1,2,3}{\node[text=vermilion] (C\i) at (\i,1) {$C_{\i}$};}
\node[text=linkblue] (C0) at (0,1) {$C_0$};
\node[text=linkblue] (C4) at (4,1) {$C_4$};
\node[left] at (C0.west) {$s=$};
\node[right] at (C4.east) {$=t$};
\foreach \i/\j in {0/1,1/2,2/3,3/4}
 \draw[->,very thick] (C\i)--(C\j);
\foreach \i/\j in {0/1,2/3}{
 \draw[->] (A\i)--(A\j);
 \draw[->] (B\i)--(B\j);
 \draw[->] (A\i)--(C\j);
 \draw[->] (C\i)--(B\j);
}
\foreach \i/\j in {1/2,3/4}{
 \foreach \r in {A,B}{
  \draw[->] (\r\i) to[bend left=14] (\r\j);
  \draw[->] (\r\i) to[bend right=14] (\r\j);
 }
}
\foreach \n in {A3,A4,B0}{\draw[thin] (\n) ellipse [x radius=10pt,y radius=8pt];}
\end{tikzpicture}
\caption{The three chains for $n=4$. The circled vertices make false
predictions. The choice of $A$ excludes the two upper vertices and
includes the lower one, so none is charged by \eqref{eq:errors}.}
\label{fig:chains}
\end{figure}

\begin{example}[Role of the forward-closed set $A$]\label{ex:set-a}
Take a single blue edge $s\to t$ together with a disjoint set of $r$ red
vertices having every edge $x_i\to x_j$ for $i<j$. With $A=S=\{s,t\}$, every
red vertex lies in $R^-$, and each subset gives a distinct increasing path, so
$\tau(D[R^-])=2^r$. Taking $A=V$ instead still satisfies \eqref{eq:closed} and
leaves both $R^-$ and $B^-$ empty.
\end{example}

\clearpage
\phantomsection

\clearpage
\appendix
\section{An alternative construction using landmarks}\label{sec:landmarks}

The proof in the main text uses grades to stop after two light steps. Here we
give an alternative without grades in which a sparse set of vertices determines
where to stop, illustrating why locating these stopping points locally incurs
an extra factor of $O(\log\log n)$ in space.

\begin{theorem}\label{thm:alternate}
With $n=N+E+M+2$, both tasks in Theorem~\ref{thm:main} admit a deterministic
$O(\log n\log\log n)$-space algorithm using blocks without grades.
\end{theorem}

\subsection{Local landmark selection}\label{sec:landmark-lemma}

Drop all grades from the construction of Section~\ref{sec:blocks}, and renew
only at heavy columns. At an inspection $(a,j,\delta)$ with $\delta=0$, each
surviving row has at most one exit. Restricting to those light exits whose
heads lie in $Y=X_{a-1,j}$ defines a partial function $\phi:Y\to Y$ (the
ungraded analogue of \eqref{eq:old} checked inductively below shows that all
light exits with $\delta=0$ have heads in $Y$). Because every exit represents
a nonempty path in the DAG $D$, the partial function $\phi$ is acyclic, and its
indegree is less than $T_1$; note that distinct forward paths may still merge.

\begin{lemma}[Landmarks]\label{lem:landmark}
Fix $R=2^{20}$. For any acyclic partial function $\phi:Y\to Y$ of bounded
indegree, there exist a set $A\subseteq Y$ and an absolute constant $K_0$ such
that $|A|\le |Y|/(R+1)$ and every directed path of $K_0$ edges meets $A$ after
its initial vertex. Given a rotation for $\phi$ with constant-size numbers and
distinct $B$-bit vertex names, membership in $A$ can be tested with one cursor
and $O(\log(B+2))$ extra bits, restoring the cursor.
\end{lemma}
\begin{proof}
First color $Y$ with a constant number $C_0$ of colors so that $v$ and
$\phi^i(v)$ receive different colors whenever $1\le i\le R$ and $\phi^i(v)$
exists. Starting from the $B$-bit vertex names, apply Cole--Vishkin color
reduction \cite{CV} simultaneously at all $R$ distances: given $t$-bit colors,
the $i$th component of the new color of $v$ records the first bit position
where the colors of $v$ and $\phi^i(v)$ differ together with the bit of $v$ at
that position (using a special symbol if $\phi^i(v)$ does not exist). Equal
$i$th components at $v$ and $\phi^i(v)$ would imply agreement at the recorded
bit, a contradiction. The new color length is $R\ceil{\log(2t+1)}$. Fix a
constant threshold above which this is at most $\sqrt t$, and stop once the
length reaches that threshold.

Define $A$ to consist of the center of every directed window of $2R$ edges in
which the center has strictly smallest color. For each $v\in A$, choose one
witnessing window and charge its first $R+1$ vertices
(Figure~\ref{fig:landmarks}). If two such charge sets intersect, then the
forward orbit of a common vertex contains both centers within $R$ steps, so
both centers lie in both windows, contradicting strict minimality. Hence the
charge sets are disjoint even when directed paths merge, and
$|A|\le |Y|/(R+1)$.

On any directed path of $2R(C_0+1)$ edges, start at the midpoint and repeatedly
move along the path in either direction to a strictly smaller color within
distance $R$ whenever possible. Fewer than $C_0$ moves can occur, leaving at
least $R$ edges on either side; the coloring property then makes the final
vertex a strict minimum in its window. Applying this to the path after its
initial vertex gives $K_0=1+2R(C_0+1)$.

To test whether a vertex belongs to $A$, enumerate its predecessor paths of
length $R$ and extend each forward through the vertex by $R$ more edges.
Bounded indegree and fixed $R$ yield constantly many choices; check each full
window and retrace even incomplete walks using inverse numbers. To read a bit
of a reduced color, recompute its component by comparing earlier color bits in
order, undoing the intervening moves. A reduction from $t$ bits retains
$O(\log(t+2))$ bits for indices and $O(1)$ bits for the walk; the square-root
decrease bounds the sum over rounds by $O(\log(B+2))$. At the bottom level,
read the appropriate bit of the vertex name directly.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\footnotesize]
  \fill[linkgreen!16,rounded corners=2pt] (1.6,0.92) rectangle (5.2,1.48);
  \fill[linkblue!8,rounded corners=2pt] (5.2,0.92) rectangle (8.8,1.48);
  \fill[linkgreen!16,rounded corners=2pt] (9.5,0.92) rectangle (12.5,1.48);

  \draw[->,linkblue!80] (0.2,1.2) -- (13.4,1.2) node[right,text=black] {$\phi$-orbit};
  \draw[->,linkblue!60] (0.0,2.15) to[out=-12,in=145] (1.45,1.22);
  \node[above,text=linkblue!80,align=center] at (0.65,2.18) {merging\\predecessor};

  \fill[linkgreen] (1.6,1.2) circle(2pt);
  \fill[vermilion] (5.2,1.2) circle(3pt) node[below=4pt,text=vermilion] {$v\in A$ (strict min)};
  \fill[linkblue] (8.8,1.2) circle(2pt);
  \fill[vermilion] (12.5,1.2) circle(3pt) node[below=4pt,text=vermilion] {$v'\in A$};

  \draw[decorate,decoration={brace,amplitude=4pt},thick,linkgreen]
    (1.6,1.58) -- (5.2,1.58)
    node[midway,above=5pt,text=linkgreen] {charged prefix ($R+1$ vertices)};
  \draw[decorate,decoration={brace,amplitude=4pt},thick,linkblue]
    (5.2,1.58) -- (8.8,1.58)
    node[midway,above=5pt,text=linkblue] {$R$ forward edges};
  \draw[decorate,decoration={brace,amplitude=4pt,mirror},thick]
    (1.6,0.48) -- (8.8,0.48)
    node[midway,below=5pt] {witnessing window of $2R$ edges};

  \node[above=2pt,text=linkgreen] at (11.0,1.52) {disjoint charge};
\end{tikzpicture}
\caption{Charging argument in Lemma~\ref{lem:landmark}. Each landmark $v\in A$
is a strict color minimum in a $2R$-edge directed window and charges its first
$R+1$ vertices. Because $\phi$ is a partial function, any vertex in two
charged prefixes would reach both centers within $R$ forward steps, putting
each center in the other's window and contradicting strict minimality.}
\label{fig:landmarks}
\end{figure}

\subsection{Adaptation of the block construction}\label{sec:landmark-adapt}

We now modify the block construction of Sections~\ref{sec:blocks}--\ref{sec:access}
as follows. Keep the same inspection schedule and delays, replace
\eqref{eq:mark} by the heavy columns together (when $\delta=0$) with the
landmarks $A$ of $\phi$, and retain \eqref{eq:gate} without grades. For a light
exit with $\delta=0$, apply Stop with class $10$ if its head is a landmark, and
otherwise Follow it and repeat at the next position; Lemma~\ref{lem:landmark}
bounds the number of consecutive follow steps by $K_0-1$.

Three adjustments adapt the analysis and decoding proofs:
\begin{enumerate}
\item \emph{Density.} Put $D_{m,j}=N2^{\rho-m+3j/2}$. Each surviving row
contributes fewer than $2^k$ exits. By Lemma~\ref{lem:landmark}, the number of
marked vertices for one inspection is at most
\[
 \left(\frac{2^k}{T_k}+\frac{\ind{\{\delta=0\}}}{R+1}\right)
 D_{a-1,j}\le 2^{-16k}D_{a,j},
\]
so the geometric sum in Lemma~\ref{lem:density} is unchanged.

\item \emph{Exit witnesses.} Omit the length bound from
Theorem~\ref{thm:invariants}. The old witness at $r=m+\delta$ gives
$y\in X_{r,i}\subseteq X_{m,j}\subseteq X_{m-1,j}$, justifying every follow
step and ensuring that every light exit with $\delta=0$ lands in $Y$. Both
heavy heads and stopping landmarks are marked, so persistence and
\eqref{eq:oldmu} give witness $i=j$ at level $m+10k$. The remaining rules, the
trace bound, and the proof of \eqref{eq:miss} depend only on classes, widths,
and bands, and apply at each of the boundedly many positions. At the top band,
$D_{b,J}=N2^{\rho-34L}<1$, as required.

\item \emph{Queries.} The light rank rotations at $\delta=0$ implement $\phi$
prior to any landmark test, so we supply them directly to
Lemma~\ref{lem:landmark} without creating a recursive test at the same cell. To
check whether $y$ is marked at $(a,j,\delta)$, first test whether column $y$ is
heavy; if not and $\delta=0$, test the Stop rule in reverse at rank $0$. Every
landmark has an incoming edge in its witnessing window, and all light entries
entering a landmark stop there, so this detects exactly the landmarks. The
table still includes all surviving old rows even if their tails lose
eligibility later.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:alternate}]
Replace the follow bit in Lemma~\ref{lem:rotation} by the number of follow
steps in $\ceil{\log K_0}$ bits together with their local ranks, and omit grade
offsets. Each follow step uses at most $96$ bits, so setting $C=1024(K_0+1)$
preserves the length bounds in Lemma~\ref{lem:rotation}. Scans visit and
retrace all visited positions.

Use the ungraded potential $\Phi_0(q)=10(m+j)+\beta(q)$. The proof of
Lemma~\ref{lem:space} now retains $O(\Phi_0(q)-\Phi_0(q')+\log(B+2))$ bits per
recursive call, with the $\log(B+2)$ term coming from the landmark test. Since
$\Phi_0$ decreases strictly from $O(B)$, the recursion stack uses
$O(B\log(B+2))$ bits. Applying the enumeration of Section~\ref{sec:reduction}
gives the claimed $O(\log n\log\log n)$ space bound.
\end{proof}

\end{document}